\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[letterpaper,hmargin=1.05in,top=1in,bottom=1in]{geometry}
\usepackage{graphicx}
\graphicspath{{figures/}{./}}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Ch}{\check{H}}
\DeclareMathOperator{\intr}{int}
\newcommand{\figref}[1]{Fig.~\ref{#1}}

\begin{document}

\title[Sphere recognition from spherical midsets]{Sphere recognition from spherical midsets:
closed manifolds, finite polyhedra, and subcontinua of surfaces}
\author{Lucas Alves de Almeida}
\email{lucasderiva8x@gmail.com}


\begin{abstract}
The midset of two points of a metric space is the set of points equidistant from them.
Loveland asked whether a continuum all of whose midsets are circles must be a $2$-sphere; the
analogous question for $(n-1)$-sphere midsets is open in every dimension $n\ge 2$. Allowing
arbitrary compatible metrics, we prove that such a continuum has covering dimension $n$; that a
closed topological manifold with $(n-1)$-sphere midsets is homeomorphic to $S^n$; and that a
continuum with circle midsets is homeomorphic to $S^2$ whenever it is a finite polyhedron or
embeds in a closed surface. Consequences include homotopy-sphere conclusions for ANR homology
manifolds. The methods are stability of strict distance comparisons, Baire category on pairs of
sites, and cohomology classes followed as two sites exchange places.
\end{abstract}

\setcounter{tocdepth}{1}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The problem}\label{ss:problem}
For distinct points $a,b$ of a metric space $(X,d)$, the \emph{midset} of $a$ and $b$ is
\[
M(a,b)=\{x\in X:\ d(x,a)=d(x,b)\}.
\]
We call $a,b$ the \emph{sites} and a point $x$ at which distances are compared an
\emph{observer}. In Euclidean space $M(a,b)$ is the perpendicular bisector hyperplane; on the
round sphere with the chordal metric it is a great sphere. The question behind this paper asks
how far the topology of midsets determines the topology of the space, when the metric is an
arbitrary metric compatible with the topology.

The one-dimensional prototype is the \emph{double midset property}: every midset has exactly
two points, a $0$-sphere. Loveland and Wayment \cite{LW} studied curves with this property and
conjectured that a nondegenerate metric continuum with the double midset property is a simple
closed curve. For complete convex metrics the conjecture was settled by Loveland and Valentine
\cite{LV75}; the author's preprint \cite{Almeida} gives a proof for arbitrary metric continua,
which is the case $n=1$ of Conjecture~\ref{conj:main} below. Replacing the $0$-sphere by a
circle leads to the question raised by Loveland in \cite[p.~495]{Loveland77}, whether a continuum
all of whose midsets are simple closed curves must be a $2$-sphere. Hattori's survey records the
compact-space formulation \cite[Section~2]{Hattori}. We use the continuum formulation of
\cite[Conjecture~13.2]{Almeida}.

\begin{conjecture}[the $(n-1)$-sphere midset conjecture]\label{conj:main}
Let $n\ge 1$ and let $(X,d)$ be a metric continuum (a nondegenerate compact connected metric
space) in which every midset of two distinct points is homeomorphic to $S^{n-1}$. Then $X$ is
homeomorphic to $S^n$.
\end{conjecture}

For $n=1$ connectedness cannot be dropped: in the four-point space in which all nonzero distances
equal one, the midset of any two points consists of the other two \cite[Section~13]{Almeida}.
For $n\ge 2$, connectedness follows from the midset hypothesis (Lemma~\ref{lem:connected}; see
also \cite[Theorem~2.1]{Loveland77}). The higher-dimensional formulation also appears in Loveland
and Loveland \cite[p.~489]{LL97}. Two kinds of earlier results bear on it. First, metric rigidity
under convexity: Loveland and Valentine showed that a nondegenerate compact space whose midsets
are convex $1$-spheres satisfying a segment condition is isometric to a round $2$-sphere
\cite{LV73}, and D\k{e}bski, Kawamura and Yamada proved that a nondegenerate compact subset of
$\R^n$, $n\ge 3$, whose Euclidean midsets are boundaries of convex $(n-1)$-cells is itself the
boundary of a convex $n$-cell \cite{DKY}; see also \cite[Theorem~8(c)]{Hattori}. Second,
topological recognition in dimension two: Loveland proved that a space with circle midsets is a
$2$-sphere if it contains an embedded $2$-sphere, or if it is a nondegenerate compact space in
which every simple closed curve separates \cite[Theorems~3.1 and~3.2]{Loveland77}; see also
\cite[Theorem~8(a),(b)]{Hattori}.

In the present paper the metric is arbitrary. It need not be a length metric, it need not be
smooth, and a midset need not be convex in any sense. The compatible metrics with spherical
midsets on $S^2$ already form a large class (Section~\ref{ss:examples}), including chordal
metrics on boundaries of convex bodies with vertices and edges.

\subsection{Main results}\label{ss:main}
Throughout, a \emph{continuum} is a nondegenerate compact connected metric space. We say that
$(X,d)$ has \emph{spherical midsets of dimension} $n-1$ if every midset $M(a,b)$, $a\ne b$, is
homeomorphic to $S^{n-1}$; for $n=2$ we say \emph{circle midsets}.

\begin{theoremA}[Dimension; Lemma~\ref{lem:dim}]
Let $n\ge 2$. A continuum with spherical midsets of dimension $n-1$ has covering dimension exactly
$n$. More generally, if all midsets are connected closed $k$-manifolds, $k\ge 1$, possibly of
varying homeomorphism types, then $\dim X=k+1$.
\end{theoremA}

\begin{theoremB}[Closed manifolds; Theorem~\ref{thm:manifolds}]
Let $n\ge 2$. A nondegenerate closed topological manifold, equipped with any compatible metric
whose midsets are homeomorphic to $S^{n-1}$, is homeomorphic to $S^n$.
\end{theoremB}

\begin{theoremC}[Polyhedra and surfaces; Corollary~\ref{cor:polyhedra} and
Theorem~\ref{thm:surfaces}]
Let $X$ be a continuum with circle midsets. If $X$ is homeomorphic to a finite polyhedron, or if
$X$ embeds in a closed connected surface, then $X$ is homeomorphic to $S^2$.
\end{theoremC}

In Theorem~B the dimension of the manifold is not assumed in advance; it is forced by Theorem~A.
In Theorem~C the polyhedron may a priori have singular vertices and edges with several incident
triangles, and a subcontinuum of a surface may a priori have infinitely many complementary
domains. In the conclusions of Theorems~B and~C the round chordal metric realizes the sphere, and
a homeomorphism transports this metric to any copy of $S^n$ (Example~\ref{ex:round}).

Two further results are used in the proofs and have independent interest. For circle midsets,
the first \v{C}ech cohomology over any field has dimension at most one
(Corollary~\ref{cor:rank}), and no compact subset is a three-page book (Lemma~\ref{lem:book}). In
every dimension, the cohomology in degrees $1,\dots,n-2$ vanishes (Lemma~\ref{lem:vanishing}), and
if there is a nonzero top class over a field then the top cohomology is one-dimensional and the
cohomology in degree $n-1$ vanishes (Lemma~\ref{lem:carrier}). Combining these with classical
recognition theorems gives conclusions under further hypotheses on the underlying space
(Section~\ref{sec:further}).

\begin{theoremD}[Proposition~\ref{prop:anr} and Corollaries~\ref{cor:anrhm}
to~\ref{cor:gspace}]
Let $X$ be a continuum with spherical midsets of dimension $n-1$.
\begin{enumerate}
\item[(i)] If $n\ge 3$ and $X$ is an ANR, then $X$ is simply connected and $H_i(X;\Z)=0$ for
$1\le i\le n-2$. If moreover $\Ch^n(X;F)\ne 0$ for $F=\Q$ and every $F=\F_p$, then $X$ is
homotopy equivalent to $S^n$.
\item[(ii)] If $n\ge 3$ and $X$ is an ANR homology $n$-manifold, then $X$ is homotopy equivalent
to $S^n$; if moreover $n\ge 5$ and $X$ is resolvable and has the disjoint disks property, then
$X\cong S^n$.
\item[(iii)] If $n=2$ and $X$ is a cohomology $2$-manifold over $\Z$ (in the sense of Bredon),
then $X\cong S^2$; if $2\le n\le 4$ and $X$ is a Busemann $G$-space, then $X\cong S^n$.
\end{enumerate}
\end{theoremD}

We stress what is \emph{not} proved. Conjecture~\ref{conj:main} remains open for every $n\ge 2$,
including $n=2$. The results above recognize the sphere inside specified classes of spaces, or
prove partial structure (dimension, vanishing of cohomology, exclusion of local models) for all
spaces with the midset property.

\subsection{Status of Question 13.3 of \texorpdfstring{\cite{Almeida}}{[1]}}\label{ss:status}
The preprint \cite[Section~13]{Almeida} ends with three questions about the $(n-1)$-sphere midset
property, $n\ge 2$: (a) is Conjecture~\ref{conj:main} true for $n=2$; (b) is a continuum with the
property locally connected, and is its dimension exactly $n$; (c) is a nondegenerate compact
metric space with the property necessarily connected? Parts (b) and (c) are now settled.
\begin{itemize}
\item The dimension clause of (b) is Theorem~A of this paper.
\item Part (c) has an affirmative answer. Loveland's Theorem~2.1 gives it whenever every midset
is nondegenerate and connected \cite{Loveland77}; Lemma~\ref{lem:connected} gives a short
self-contained proof when every midset is connected and contains a circle.
\item Local connectedness in (b) is also due to Loveland. Spheres of positive dimension are
nondegenerate, path connected and locally connected, so his Theorems~2.2 and~2.3 give path
connectedness and local connectedness, respectively \cite{Loveland77}. These results predate
\cite{Almeida}.
\item Part (a) remains open. Theorems~B and~C answer it affirmatively inside the classes of
closed surfaces, finite polyhedra and subcontinua of closed surfaces.
\end{itemize}

\subsection{The main ideas and their origin}\label{ss:ideas}
Fix a pair $t=(a,b)$ of distinct sites and the \emph{comparison function}
$f_t(x)=d(x,a)-d(x,b)$. Its zero set is the midset $K_t$, and it divides $X$ into the two open
sides $U_t^-\ni a$ and $U_t^+\ni b$. Five mechanisms recur.

\emph{(1) Strict comparisons persist.} The triangle inequality gives
$\|f_t-f_s\|_\infty\le d(a,a')+d(b,b')$ for $s=(a',b')$. Hence a strict inequality between two
distances is preserved under small motions of the sites, and the midset and the two closed sides
vary upper semicontinuously with the sites (Lemma~\ref{lem:stability}).

\emph{(2) Exchanging the sites.} Moving the sites continuously until they have changed places
interchanges the two sides (\figref{fig:exchange}). Any invariant that is locally constant in $t$
and labels the two sides therefore equals its own relabelling. When the invariant is a splitting
of a fixed cohomology group into ``classes living on the $a$-side'' and ``classes living on the
$b$-side'', the two summands must be equal, hence zero. This proves the vanishing of cohomology
in middle degrees and the triviality of the fundamental group of closed manifolds of dimension
$\ge 3$; combined with a top class (the carrier lemma, Lemma~\ref{lem:carrier}) it also kills
cohomology in degree $n-1$, which for closed surfaces gives the vanishing of the first
cohomology.

\emph{(3) Baire category on pairs of sites.} The space of pairs $X^2\setminus\Delta$ is a Baire
space. A countable family of closed conditions covering it must have one member with interior,
which contains a product of two disjoint open sets. In Theorem~A this selects one cohomology class
that detects every midset on a rectangle of pairs. Each other class then has locally constant
evaluation there, and connectedness makes the whole restriction functional constant on the slice
used in the proof. The resulting common midset $K$ is then the midset of two sites of the slice,
so it must meet the slice, although the slice consists of sites of pairs with midset $K$.

\emph{(4) Local rigidity of a touching strand.} If a strand of a midset in a plane chart has the
same sign on both of its local sides, then (for generic pairs) the strand does not move when the
sites move (Lemma~\ref{lem:rigidity}). Observers on such a strand therefore have constant distance
to all nearby sites, which is very restrictive. This is the key to excluding boundary charts
(Theorem~\ref{thm:boundary}).

\emph{(5) Equivariant maps to the circle.} The splitting of first cohomology in (2) defines a
labelling of pairs of sites that is compatible with the exchange of sites. It produces an
equivariant map from the deleted product of $X$ to the circle, which is forbidden on $K_5$ and
$K_{3,3}$ by the van Kampen obstruction (Theorem~\ref{thm:exchange-graph}). This gives
planarity, and with an additional edge it excludes proper planar subcontinua.

\emph{What carries over from two-point midsets.} The argument of \cite{Almeida} for the double
midset conjecture for metric continua combines perturbation, counting and category arguments.
Three of its ideas are used again here, and a fourth reappears in a modified form: the persistence
of strict comparisons under perturbation of sites (``protected signs''); Baire category on pairs
of sites, with the conclusion that a property holds on an open rectangle of pairs; and the grid
lemma \cite[Lemma~2.9]{Almeida}: removing from a product of two connected spaces the product of
two closed nowhere dense subsets leaves a connected set. We reprove the grid lemma where it is
used (Lemma~\ref{lem:grid}). The fourth is the notion of a zero at which the comparison function
does not change sign (a ``touch'' in \cite[Definition~5.3]{Almeida}) reappears as a same-sign
strand in Lemma~\ref{lem:rigidity}.

What does not carry over is the counting of individual zeros and the reduction to finite trees,
which depend on the cardinality two of a $0$-sphere. In dimension two, zeros of a comparison
function are not isolated, and the analogue of ``a third zero'' is not available. The arguments
below replace counting by the topology of a circle and the \v{C}ech cohomology of its closed
subsets: a proper compact subset of $S^{n-1}$ has vanishing $(n-1)$-dimensional cohomology, while
$S^{n-1}$ itself does not.

\emph{Organization.} Section~\ref{sec:conventions} fixes conventions and gives examples.
Section~\ref{sec:every} proves the results valid for all spaces with spherical midsets
(connectedness, vanishing, dimension, the carrier lemma for a top class, no low-dimensional open
patches, and, for circle midsets, no separation by two points). Section~\ref{sec:manifolds} proves
Theorem~B. Section~\ref{sec:books} excludes three-page books and treats polyhedra with a top
class. Section~\ref{sec:boundary} excludes boundary charts and completes the polyhedral case.
Section~\ref{sec:graph} constructs the exchange graph, and Section~\ref{sec:surfaces} treats the
planar case, proves the rank bound and completes Theorem~C. Section~\ref{sec:further} derives
Theorem~D and other consequences. Section~\ref{sec:scope} records what the methods do not give.
Figure~\ref{fig:dependencies} shows the logical dependencies.

\begin{figure}[ht]
\centering
\includegraphics{fig01.pdf}
\caption{The main logical dependencies (Lemma~\ref{lem:stability} and Lemma~\ref{lem:patches}
are also used in several places not drawn). Blue: valid for spherical midsets in every dimension.
Green: closed manifolds, and (for Lemma~\ref{lem:pi1}) semilocally simply connected spaces.
Orange: circle midsets ($n=2$). Purple: consequences under further hypotheses on the underlying
space.}\label{fig:dependencies}
\end{figure}

\section{Conventions, tools and examples}\label{sec:conventions}

\subsection{Notation}\label{ss:notation}
Let $(X,d)$ be a nondegenerate compact metric space with spherical midsets of dimension $n-1$,
$n\ge 2$. By Lemma~\ref{lem:connected} below, $X$ is a continuum. Put $T=X^2\setminus\Delta$,
where $\Delta$ is the diagonal; this is the space of \emph{pairs of sites}. For $t=(a,b)\in T$ let
$\tau t=(b,a)$ be the \emph{swap} and define
\[
f_t(x)=d(x,a)-d(x,b),\qquad K_t=f_t^{-1}(0)=M(a,b),
\]
\[
U_t^\pm=\{x:\ \pm f_t(x)>0\},\qquad D_t^\pm=\{x:\ \pm f_t(x)\ge 0\}.
\]
Thus $a\in U_t^-$, $b\in U_t^+$, the two \emph{closed sides} $D_t^\pm$ cover $X$ and meet exactly
in $K_t$, and $D_{\tau t}^\pm=D_t^\mp$. A site never lies on its own midset.

\subsection{Cohomology}\label{ss:cohomology}
We use \v{C}ech cohomology $\Ch^*$ of compact metric spaces and pairs, with coefficients in an
abelian group or field. On paracompact Hausdorff spaces it agrees with Alexander--Spanier
cohomology, and on compact manifolds, polyhedra and compact ANRs (which are locally contractible)
it agrees with singular cohomology \cite[Chapter~6, Sections~8--9]{Spanier}. We use four standard
properties, proved for Alexander--Spanier cohomology in \cite[Chapter~6, Sections~1, 4--6]{Spanier}
except where another source is given:
\begin{itemize}
\item[(C1)] \emph{Closed Mayer--Vietoris.} For compact $X=A\cup B$ with $A,B$ closed there is an
exact sequence
$\cdots\to\Ch^{q-1}(A\cap B)\xrightarrow{\delta}\Ch^q(X)\to\Ch^q(A)\oplus\Ch^q(B)\to\Ch^q(A\cap
B)\to\cdots$.
\item[(C2)] \emph{Tautness and continuity.} If $C\subset X$ is compact and $u\in\Ch^q(X)$
restricts to zero on $C$, then $u$ restricts to zero on some closed neighbourhood of $C$. If
$Y_1\supset Y_2\supset\cdots$ (or any chain) are compact, then
$\Ch^q(\bigcap Y_i)=\varinjlim\Ch^q(Y_i)$.
\item[(C3)] \emph{Dimension.} If $\dim X\le m$, then $\Ch^q(X,C)=0$ for every closed $C$ and
$q>m$. (Open covers of order at most $m+1$ are cofinal, their nerves have dimension at most $m$,
and so the relative cochains vanish above degree $m$; see \cite[Chapter~VIII]{HurewiczWallman}.)
Consequently restriction $\Ch^m(X)\to\Ch^m(C)$ is surjective, by the exact sequence of the pair.
\item[(C4)] \emph{Alexander duality in a sphere.} For $m\ge 1$, a proper compact subset $E$ of
$S^m$ has $\Ch^m(E;L)=0$ for every coefficient group $L$, and for compact $E\subset S^2$ there is
an isomorphism $\tilde H_0(S^2\setminus E;\F_2)\cong\Ch^1(E;\F_2)$, natural with respect to
inclusions $E'\subset E$ (restriction $\Ch^1(E)\to\Ch^1(E')$ corresponds to the map induced by
$S^2\setminus E\subset S^2\setminus E'$) \cite[Chapter~6, Section~2]{Spanier}.
\end{itemize}
The ``degree'' of a map $q:C\to S^1$ from a space $C$ homeomorphic to a circle is used only
mod~$2$; it is well defined without choosing a parametrization, as the induced map on
$\Ch^1(\cdot\,;\F_2)$.

\subsection{Local connectedness}\label{ss:lc}
Since $S^{n-1}$ is locally connected for $n\ge 2$, \emph{$X$ is a Peano continuum}: it is
connected by Lemma~\ref{lem:connected} and locally connected by Proposition~\ref{prop:lc} in
Subsection~\ref{ss:lcproof}, a result due to Loveland \cite[Theorems~2.2--2.3]{Loveland77} of
which we include a short self-contained proof. In particular every point has arbitrarily small
connected open neighbourhoods, and connected open subsets of $X$ are arcwise connected
\cite[Theorem~8.26]{Nadler}. This is used in Lemma~\ref{lem:twopoint}, in Lemma~\ref{lem:pi1}
and in the results of Sections~\ref{sec:graph} and~\ref{sec:surfaces}
(Section~\ref{sec:boundary} uses it only in Lemma~\ref{lem:rigidity}, for small connected
neighbourhoods of the two sites; in its application in Theorem~\ref{thm:boundary} both sites lie
in a plane chart, where this is automatic); the proofs of Lemmas~\ref{lem:connected}
to~\ref{lem:patches} and~\ref{lem:book}, and of the case $n=2$ of Theorem~\ref{thm:manifolds}, do
not use it. Lemma~\ref{lem:connected} is proved without this subsection, so citing it here is not
circular. For closed manifolds and finite polyhedra local connectedness is automatic, so
Theorem~B and the polyhedral case of Theorem~C do not need Proposition~\ref{prop:lc} at all.

\subsection{Examples}\label{ss:examples}

\begin{example}[the round sphere]\label{ex:round}
For distinct unit vectors $a,b\in S^n\subset\R^{n+1}$ and the chordal metric $d(x,y)=|x-y|$,
the condition $|x-a|^2=|x-b|^2$ is equivalent to $x\cdot(a-b)=0$. So $M(a,b)$ is the great
sphere $S^n\cap(a-b)^\perp\cong S^{n-1}$. Transporting this metric by any homeomorphism
$h:Y\to S^n$ shows that every space homeomorphic to $S^n$ carries a compatible metric with
spherical midsets. See \figref{fig:examples}, left.
\end{example}

\begin{example}[convex surfaces]\label{ex:convex}
Let $Q\subset\R^3$ be a compact convex set with nonempty interior and let $X=\partial Q$ carry the
chordal metric. Every midset is a circle.
\end{example}

\begin{proof}
For distinct $a,b\in X$ let $P$ be the perpendicular bisector plane, so that $M(a,b)=X\cap P$,
and $a,b$ lie strictly on opposite sides of $P$. Choose $o\in\intr Q$. For small $\varepsilon>0$
the points $(1-\varepsilon)a+\varepsilon o$ and $(1-\varepsilon)b+\varepsilon o$ lie in $\intr Q$
and still on opposite sides of $P$, so the segment between them crosses $P$ inside $\intr Q$.
Hence $P\cap Q$ is a compact convex planar set with nonempty relative interior, and its relative
boundary is a circle (by radial projection from a relative interior point). It remains to see
that this relative boundary equals $P\cap\partial Q$. If $p\in P\cap\partial Q$ were a relative
interior point of $P\cap Q$, a supporting plane $S$ of $Q$ at $p$ would contain a disc of $P$
around $p$ lying on one side of $S$, hence $S=P$; but then $Q$ lies on one side of $P$,
contradicting $P\cap\intr Q\neq\varnothing$. Conversely a relative boundary point of $P\cap Q$
cannot lie in $\intr Q$.
\end{proof}

This family contains the boundaries of polytopes (for instance a regular tetrahedron,
\figref{fig:examples}, centre) and of cones, so a metric with circle midsets on $S^2$ can have
vertices, edges and points at which no tangent plane exists. The theorems of this paper allow
such metrics.

\begin{example}[a test case where the hypothesis fails]\label{ex:rp2}
\begin{sloppypar}
On the real projective plane, with $d([x],[y])=\min\{|x-y|,|x+y|\}$ for unit vectors
$x,y\in\R^3$, the condition $d([x],[a])=d([x],[b])$ is $|x\cdot a|=|x\cdot b|$ (because
$\min\{|x-a|,|x+a|\}^2=2-2|x\cdot a|$), that is $x\cdot(a-b)=0$ or $x\cdot(a+b)=0$. The vectors
$a-b$ and $a+b$ are nonzero (as $[a]\neq[b]$) and orthogonal, so every midset is the union of two
distinct projective lines meeting in exactly one point: a wedge of two circles, not a circle
(\figref{fig:examples}, right). The example shows where the exchange arguments use the
hypothesis. Here $\Ch^1(K_t;\F_2)\cong\F_2^2$, whereas the side-labelling argument of
Theorem~\ref{thm:exchange-graph} uses $\dim_F\Ch^1(K_t;F)\le 1$. Since $K_t$ is connected, the
closed Mayer--Vietoris sequence still shows that restriction of $\Ch^1(X;\F_2)$ to the two closed
sides is injective, with image the pairs of classes that agree on $K_t$; it is the bound on
$\Ch^1(K_t)$ that fails. By Theorem~\ref{thm:manifolds}, no compatible metric on $\R P^2$ has
circle midsets.
\end{sloppypar}
\end{example}

\begin{figure}[ht]
\centering
\includegraphics{fig02.pdf}
\caption{Examples. Left: on the round sphere the midset of $a,b$ is a great circle and the two
sides are open hemispheres. Centre: on the boundary of a convex body (here a tetrahedron) midsets
are plane sections, which may pass through edges and vertices. Right: in the disc model of
$\R P^2$ (antipodal boundary points identified) a midset is the union of two projective lines
meeting at one point; the midset hypothesis fails.}\label{fig:examples}
\end{figure}

\subsection{Local connectedness from the midsets}\label{ss:lcproof}

\emph{Role.} Every argument in Lemma~\ref{lem:twopoint}, Lemma~\ref{lem:pi1} and
Sections~\ref{sec:graph} and~\ref{sec:surfaces} that moves inside $X$ along a path, an arc or a
small connected neighbourhood needs $X$ to be a Peano continuum: the arcs of
Lemma~\ref{lem:twopoint}, the admissible neighbourhoods of Lemma~\ref{lem:pi1}, Claytor's theorem
in Theorem~\ref{thm:exchange-graph} and Proposition~\ref{prop:planar}, and the hypothesis of
Lemma~\ref{lem:capping} as it is applied in Theorem~\ref{thm:surfaces}. For a closed manifold or a
finite polyhedron this is automatic. For an abstract continuum with spherical midsets, in
particular for the surface case of Theorem~C and for Corollary~\ref{cor:rank}, it is not, and
within this paper Proposition~\ref{prop:lc} below is its only source. For midsets that are
nondegenerate, connected and locally connected, which covers spherical midsets, the result is due
to Loveland \cite[Theorems~2.2--2.3]{Loveland77}. We include a short self-contained proof, so that
no result of this paper depends on reading~\cite{Loveland77}. Besides the connectedness of $X$, the
proof uses nothing about the midsets except that they are locally connected: neither their
connectedness nor their dimension nor their topological type plays a role. Connectedness of $X$
cannot be dropped: in $\{0\}\cup\{1/k:k\ge1\}\subset\R$ every midset has at most one point, yet
the space is not locally connected.

\emph{Idea.} A continuum that is not locally connected looks, near a bad point $p$, like a comb:
thin pieces of a small ball accumulate at $p$ without being joined to it inside the ball. Choose a
second site $y$ at a fixed distance from $p$ that the pieces reach. The comparison function
$f_{(p,y)}$ is negative near $p$ and positive near $y$, so the midset $M(p,y)$ crosses every piece
(\figref{fig:prop24}, left). The crossing points accumulate at a point $m$ of $M(p,y)$, and a
small connected neighbourhood of $m$ in the midset would tie infinitely many pieces into one
component of the ball, together with $p$. So the midset inherits the comb and cannot be locally
connected at $m$. Example~\ref{ex:sine} shows this in the topologist's sine curve
(\figref{fig:prop24}, right).

\begin{figure}[ht]
\centering
\includegraphics{fig-prop24.pdf}
\caption{Left: the argument of Proposition~\ref{prop:lc}. Points $x_k\to p$ lie in components
$K_k$ of the ball $N_{\varepsilon/2}(p)$ that miss the component of $p$ in $N_\varepsilon(p)$
(thick). Each $K_k$ reaches the sphere $d(p,\cdot)=\varepsilon/2$ at $y_k$, near $y$, so it
crosses the midset $M(p,y)$ at $m_k$; the $m_k$ converge to $m$, and a connected neighbourhood
$V$ of $m$ in the midset would join $x_k$ to $p$. Right: Example~\ref{ex:sine}, the topologist's
sine curve with $a=(0,\frac12)$, $b=(0,-\frac12)$; the midset (red) is a convergent sequence with
its limit. The sides $U^\pm$ are shaded as in \figref{fig:examples}.}\label{fig:prop24}
\end{figure}

\begin{proposition}[local connectedness; cf.\ Loveland \cite{Loveland77}]\label{prop:lc}
Let $(X,d)$ be a continuum in which the midset $M(a,b)$ of every two distinct points is locally
connected. Then $X$ is locally connected. In particular, a nondegenerate compact metric space with
spherical midsets of dimension $n-1\ge1$ is a Peano continuum, every point has arbitrarily small
connected open neighbourhoods, and connected open subsets of $X$ are arcwise connected.
\end{proposition}

\begin{proof}
For $p\in X$ and $r>0$ write $N_r(p)=\{x\in X:d(p,x)\le r\}$. We use three standard facts.
(i) A space that is connected im kleinen at every point is locally connected
\cite[Exercise~5.22]{Nadler}; since the sets $N_r(p)$, $r>0$, form a neighbourhood base at $p$,
$X$ is connected im kleinen at $p$ as soon as, for every $r>0$, the component of $p$ in $N_r(p)$
is a neighbourhood of $p$. (ii) \emph{Boundary bumping}: if $E$ is a nonempty proper closed subset
of a continuum $X$, every component of $E$ meets the boundary of $E$ \cite[Theorem~5.6]{Nadler};
the boundary of $N_r(p)$ lies in the sphere $\{x:d(p,x)=r\}$. (iii) Components of a closed set are
closed. We may assume that $X$ has at least two points. Each passage to a subsequence below
re-indexes all the sequences $x_k$, $K_k$, $y_k$, $m_k$ together.

\emph{Step 1: a bad point.} Suppose $X$ is not locally connected. By (i) there are $p\in X$ and
$\varepsilon_0>0$ such that the component of $p$ in $N_{\varepsilon_0}(p)$ is not a neighbourhood
of $p$. For $0<\varepsilon\le\varepsilon_0$ the component of $p$ in $N_\varepsilon(p)$ is contained
in that one, so it is not a neighbourhood of $p$ either. Fix such an $\varepsilon$ with
$X\not\subset N_{\varepsilon/2}(p)$. For $x\in N_\varepsilon(p)$ let $E(x)$ denote the component of
$x$ in $N_\varepsilon(p)$; it is closed by (iii). Since $E(p)$ is not a neighbourhood of $p$, there
are points $x_k\to p$ with $x_k\notin E(p)$, and we may assume $d(p,x_k)<\varepsilon/2$ for
all~$k$.

\emph{Step 2: the pieces reach a fixed sphere.} Let $K_k$ be the component of $x_k$ in
$N_{\varepsilon/2}(p)$; it is connected, contains $x_k$ and lies in $N_\varepsilon(p)$. As
$N_{\varepsilon/2}(p)$ is a nonempty proper closed subset of $X$, boundary bumping (ii) gives a
point $y_k\in K_k$ with $d(p,y_k)=\varepsilon/2$. Passing to a subsequence, $y_k\to y$ with
$d(p,y)=\varepsilon/2$; in particular $y\neq p$.

\emph{Step 3: the midset $M(p,y)$ crosses every piece.} Let $f=f_{(p,y)}$, that is,
$f(x)=d(x,p)-d(x,y)$, so that $M(p,y)=f^{-1}(0)$. Then $f(x_k)\to f(p)=-\varepsilon/2$ and
$f(y_k)=\varepsilon/2-d(y_k,y)\to\varepsilon/2$, so for large $k$ the function $f$ is negative at
$x_k$ and positive at $y_k$. As $K_k$ is connected, it contains a point $m_k$ with $f(m_k)=0$, that
is, $m_k\in K_k\cap M(p,y)$. Passing to a further subsequence, $m_k\to m$. Then $m\in M(p,y)$,
because the midset is closed, and $d(p,m)\le\varepsilon/2$.

\emph{Step 4: a connected neighbourhood of $m$ in the midset.} Since $M(p,y)$ is locally
connected and $d(p,m)<\varepsilon$, the point $m$ has a connected neighbourhood $V$ in $M(p,y)$
with $V\subset\{x:d(p,x)<\varepsilon\}$. Then $V$ is a connected subset of $N_\varepsilon(p)$
containing $m$, so $V\subset E(m)$. For large $k$ we have $m_k\in V\subset E(m)$. The set $K_k$ is
connected, lies in $N_\varepsilon(p)$ and contains both $m_k$ and $x_k$, so $x_k\in E(m)$ for all
large $k$. Since $E(m)$ is closed and $x_k\to p$, also $p\in E(m)$, hence $E(m)=E(p)$ and
$x_k\in E(p)$ for large $k$. This contradicts the choice of the $x_k$. Hence $X$ is locally
connected.

\emph{The spherical case.} A nondegenerate compact metric space with spherical midsets of
dimension $n-1\ge1$ is connected by Lemma~\ref{lem:connected}, whose proof does not use this
subsection, and its midsets are spheres of positive dimension, which are locally connected. So
$X$ is a locally connected continuum, that is, a Peano continuum. Every point of a locally
connected space has arbitrarily small connected open neighbourhoods (its components in small open
balls), and connected open subsets of a Peano continuum are arcwise connected
\cite[Theorem~8.26]{Nadler}.
\end{proof}

Only one midset is used, $M(p,y)$, and only its local connectedness at one point~$m$. The proof
can therefore be read as a test: if $X$ fails to be connected im kleinen at $p$, then some midset
with one site at $p$ fails to be locally connected (indeed, connected im kleinen) at some point.

\begin{example}[the comb in a midset]\label{ex:sine}
Let $X\subset\R^2$ be the closure of the graph of $\sin(1/x)$, $0<x\le1$, with the Euclidean
metric; it is the union of that graph and the segment $\{0\}\times[-1,1]$, and it is a continuum
that is not locally connected at the points of the segment. For $a=(0,\frac12)$ and
$b=(0,-\frac12)$ the midset is $X\cap(\R\times\{0\})=\{(0,0)\}\cup\{(1/(k\pi),0):k\ge1\}$, a
convergent sequence together with its limit, which is not locally connected at $(0,0)$
(\figref{fig:prop24}, right). The points $(1/(k\pi),0)$, one on each oscillation of the graph,
play the role of the crossing points $m_k$ of the proof, and $(0,0)$ plays the role of~$m$. (The
pair in the proof itself has one site at the bad point $p$ and the other at distance
$\varepsilon/2$ from it; for instance $p=(0,0)$ and $y=(0,\frac12)$ give the midset
$X\cap(\R\times\{\frac14\})$, which has the same structure.)
\end{example}

\section{Comparisons and the exchange of sites}\label{sec:comparisons}

\emph{Role.} The next lemma is the precise form of mechanism (1) of Section~\ref{ss:ideas}. It
replaces the ``protected strict signs'' of \cite{Almeida}: whatever is strictly decided by $f_t$
on a compact set remains decided for all nearby pairs. Combined with tautness (C2), it shows that
a cohomology class that vanishes on a closed side $D_t^\pm$ still vanishes on the corresponding
closed side $D_s^\pm$ of every nearby pair $s$.

\begin{lemma}[stability of comparisons]\label{lem:stability}
For $t=(a,b)$ and $s=(a',b')$ in $T$,
\[
\|f_t-f_s\|_\infty\le d(a,a')+d(b,b').
\]
Consequently each of $t\mapsto K_t$, $t\mapsto D_t^-$, $t\mapsto D_t^+$ is upper
semicontinuous: for every open $W\supset K_t$ (respectively $W\supset D_t^\pm$) there is a
neighbourhood $R$ of $t$ in $T$ with $K_s\subset W$ (respectively $D_s^\pm\subset W$) for all
$s\in R$. Moreover, if $C$ is compact and $C\subset U_t^\pm$, then $C\subset U_s^\pm$ for all $s$
near $t$.
\end{lemma}

\begin{proof}
By the triangle inequality $|d(x,a)-d(x,a')|\le d(a,a')$, and similarly for $b$, which gives the
estimate. If $W\supset K_t$ is open, then $X\setminus W$ is compact and $|f_t|$ has a positive
minimum $\varepsilon$ on it; if $d(a,a')+d(b,b')<\varepsilon$, then $f_s$ has no zero outside $W$
(if $W=X$ there is nothing to prove). For $D_t^+$ apply the same argument to $f_t$, which has a
negative maximum on $X\setminus W$ when $W\supset D_t^+$; for $D_t^-$ apply it to $-f_t$. The last
assertion is the same argument applied to the positive minimum of $\pm f_t$ on $C$ (trivial if
$C=\varnothing$).
\end{proof}

\begin{lemma}[exchange paths]\label{lem:exchange-path}
There is a path $\gamma:[0,1]\to T$ with $\gamma(1)=\tau\gamma(0)$.
\end{lemma}

\begin{proof}
Choose any pair $t_0$ and an embedded circle $c:\R/2\pi\Z\to K_{t_0}$ (possible since
$K_{t_0}\cong S^{n-1}$ with $n\ge 2$). Put $\gamma(\theta/\pi)=(c(\theta),c(\theta+\pi))$ for
$\theta\in[0,\pi]$. The two entries are distinct for every $\theta$, and the endpoint is the swap
of the starting point.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{fig03.pdf}
\caption{The exchange of sites. A path of pairs from $t=(a,b)$ to $\tau t=(b,a)$ ends with the
same midset and the two closed sides interchanged. A cohomology class $v$ that splits as
$v_t^-+v_t^+$, with $v_t^\mp$ vanishing on the opposite closed side, carries its two summands
continuously along the path, and at the end the labels are reversed. The picture is schematic: in
the proofs the midset moves along the path and returns to its initial position only at the
end.}\label{fig:exchange}
\end{figure}

\section{Consequences valid in every dimension}\label{sec:every}

\subsection{Connectedness}\label{ss:connectedness}
\emph{Role.} The next lemma settles part (c) of the question recalled in the introduction by a
direct argument, and it removes any connectedness assumption from Theorems~B and~C. The mechanism
(a distance function that cannot be injective on a circle) is used repeatedly below.

\begin{lemma}\label{lem:connected}
Let $(X,d)$ be a metric space with at least two points in which every midset is connected and
contains a subset homeomorphic to a circle. Then $X$ is connected. In particular a nondegenerate
compact metric space with spherical midsets of dimension $n-1$, $n\ge 2$, is connected.
\end{lemma}

\begin{proof}
Choose distinct $a_0,b_0$. The midset $M(a_0,b_0)$ is connected and has more than one point, so it
lies in a component $C$ of $X$ with more than one point. For distinct $a,a'\in C$, the function
$f_{(a,a')}$ is negative at $a$ and positive at $a'$, so it vanishes somewhere on the connected set
$C$; thus $M(a,a')$ meets $C$, and being connected it lies in $C$. Suppose $x\in X\setminus C$.
Then $x$ lies on no midset of two points of $C$, so $d(x,\cdot)$ is injective on $C$. But $C$
contains a circle (inside $M(a,a')$), and there is no continuous injection of a circle into $\R$.
Hence $X=C$.
\end{proof}

\subsection{Vanishing of middle cohomology}\label{ss:vanishing}
\emph{Idea.} A class $v$ on $X$ is the sum of a part that lives on the $a$-side and a part that
lives on the $b$-side. Nothing distinguishes the two sides except the labels of the sites, and the
labels can be exchanged continuously (\figref{fig:exchange}). So the two parts are equal, and a
class living on both sides and vanishing on both is zero. The fixed ambient group $\Ch^q(X)$ is
what makes classes at different pairs comparable; no parametrization of the moving midsets is
needed.

\begin{lemma}[exchange vanishing]\label{lem:vanishing}
Let $L$ be an abelian group and $q\ge 1$. Suppose that for every $t\in T$ the restriction map
\[
\rho_t:\ \Ch^q(X;L)\longrightarrow\Ch^q(D_t^-;L)\oplus\Ch^q(D_t^+;L)
\]
is an isomorphism. Then $\Ch^q(X;L)=0$. The hypothesis holds for every $q$ with
$1\le q\le n-2$; hence $\Ch^q(X;L)=0$ in that range.
\end{lemma}

\begin{proof}
\emph{Step 1: the hypothesis in degrees $1\le q\le n-2$.} In the closed Mayer--Vietoris sequence
(C1) for $X=D_t^-\cup D_t^+$, the groups adjacent to $\Ch^q(X)$ are $\Ch^{q-1}(K_t)$ and
$\Ch^q(K_t)$, where $K_t\cong S^{n-1}$. If $2\le q\le n-2$ both vanish. If $q=1\le n-2$, then
$\Ch^1(K_t)=0$, and the map $\Ch^0(D_t^-)\oplus\Ch^0(D_t^+)\to\Ch^0(K_t)\cong L$ is surjective
(already on constant classes), so the connecting map into $\Ch^1(X)$ is zero. In both cases
$\rho_t$ is an isomorphism.

\emph{Step 2: splitting a class.} Fix $v\in\Ch^q(X)$. For each $t$, let $v_t^-$ and $v_t^+$ be the
unique classes with
\[
\rho_t(v_t^-)=(v|_{D_t^-},0),\qquad\rho_t(v_t^+)=(0,v|_{D_t^+}).
\]
Then $v=v_t^-+v_t^+$, the class $v_t^-$ vanishes on $D_t^+$, and $v_t^+$ vanishes on $D_t^-$.
These two properties characterize the pair: if $v=w^-+w^+$ with $w^\mp$ vanishing on $D_t^\pm$,
then $w^-|_{D_t^-}=v|_{D_t^-}-w^+|_{D_t^-}=v|_{D_t^-}$ and $w^-|_{D_t^+}=0$, so
$\rho_t(w^-)=(v|_{D_t^-},0)$ and $w^-=v_t^-$ by injectivity of $\rho_t$; likewise $w^+=v_t^+$.

\emph{Step 3: the splitting is locally constant.} By tautness (C2) the class $v_t^-$ vanishes on a
closed neighbourhood $N^+$ of $D_t^+$, and $v_t^+$ on a closed neighbourhood $N^-$ of $D_t^-$. By
Lemma~\ref{lem:stability} applied to the open sets $\intr N^\pm$, for $s$ near $t$ we have
$D_s^\pm\subset N^\pm$. Hence $v=v_t^-+v_t^+$ is a decomposition with $v_t^\mp$ vanishing on
$D_s^\pm$, and Step~2 at the pair $s$ (where $\rho_s$ is also an isomorphism, by hypothesis) gives
$v_s^\pm=v_t^\pm$.

\emph{Step 4: exchange.} Take the path $\gamma$ of Lemma~\ref{lem:exchange-path} and put
$t=\gamma(0)$, so that $\gamma(1)=\tau t$. By Step~3 the classes $v^-_{\gamma(r)}$ are locally
constant in $r$, hence constant, so $v_t^-=v_{\tau t}^-$. Since $D_{\tau t}^\pm=D_t^\mp$, the
class $v_{\tau t}^-$ vanishes on $D_t^-$ and restricts to $v$ on $D_t^+$, so it equals $v_t^+$.
Therefore $v_t^-=v_t^+$ vanishes on both closed sides, and since $\rho_t$ is injective,
$v_t^-=v_t^+=0$ and $v=v_t^-+v_t^+=0$.
\end{proof}

\emph{Where the argument stops.} In degree $n-1$ the map $\rho_t$ is still injective: for $n=2$ by
the argument of Step~1 in degree one, and for $n\ge 3$ because $\Ch^{n-2}(S^{n-1};L)=0$. But it
need not be surjective: its image is the kernel of the difference map to $\Ch^{n-1}(K_t)\ne 0$.
When $L=F$ is a field and $\Ch^n(X;F)\ne 0$, the difference map vanishes and the argument goes
through in degree $n-1$ (Lemma~\ref{lem:carrier}). For $n=2$, restricted to classes vanishing on
the midset, the argument does not kill $\Ch^1$ but still yields the side labels of
Section~\ref{sec:graph}.

\subsection{Dimension}\label{ss:dimension}
\emph{Idea.} If $\dim X=k$, degree-$k$ restriction functionals distinguish distinct midsets. The
countable group $\Ch^k(X;\F_2)$ supplies a countable cover of the space of pairs by closed sets,
one for each class. On a rectangle in one member of the cover, one class evaluates to $1$
throughout. Adding it to any test class shows that both values of the test class have open loci.
On a connected slice $A\times\{b\}$ all evaluations are therefore constant and determine one midset
$K$ (\figref{fig:thmA}). This midset misses $A$, yet it must separate two sites of $A$, which gives
the contradiction. The rectangle argument is the higher-dimensional form of the category arguments
of \cite{Almeida}. (Countability is used only for the family of classes indexing the cover; the
test classes range over all of $\Ch^k(X;\F_2)$, and no claim is made about the set of restriction
functionals or of midsets.)

\begin{lemma}[Theorem~A]\label{lem:dim}
Let $k\ge 1$ and let $X$ be a continuum all of whose midsets are connected closed $k$-manifolds.
Then $\dim X=k+1$. In particular a continuum with spherical midsets of dimension $n-1$ has
$\dim X=n$.
\end{lemma}

\begin{proof}
\emph{Step 1: the published bounds.} Janos and Martin proved that a separable metrizable space has
dimension at most $m$ if and only if it admits a totally bounded metric all of whose midsets have
dimension at most $m-1$ \cite[Theorem~1]{JanosMartin}. Our compact metric is totally bounded, so
$\dim X\le k+1$; and $X$ contains a $k$-dimensional midset, so $\dim X\ge k$. Suppose, for a
contradiction, that $\dim X=k$. Write $V=\Ch^k(X;\F_2)$.

\emph{Step 2: midsets define functionals.} For each $t$ let
$\varepsilon_t:V\to\Ch^k(K_t;\F_2)\cong\F_2$ be restriction. By (C3) with $m=k$, restriction from
$X$ to any closed subset is surjective in degree $k$, so $\varepsilon_t\ne 0$.

\emph{Step 3: different midsets define different functionals.} Let $K\ne K'$ be midsets. Neither
contains the other: if $K\subset K'$, then $K$ is open in $K'$ by invariance of domain and closed by
compactness, so $K=K'$ by connectedness. Choose a closed coordinate disc $B\subset K$ disjoint from
$K'$, and write $\mathring B$ for its interior as a disc. Let
$q:K\cup K'\to B/\partial B\cong S^k$ be the quotient map on $B$ and the constant map to the base
point on the closed set $(K\setminus\mathring B)\cup K'$; the two closed pieces meet in
$\partial B$, where both definitions give the base point, so $q$ is continuous. The pullback of
the generator of $\Ch^k(S^k;\F_2)$ is a class on $K\cup K'$ that is zero on $K'$ and nonzero on
$K$, because for a closed connected $k$-manifold $K$ the map
$\Ch^k(K,K\setminus\mathring B;\F_2)\to\Ch^k(K;\F_2)$ is an isomorphism. By (C3) it extends to a
class $u\in V$, and $\varepsilon_K(u)\ne\varepsilon_{K'}(u)$.

\emph{Step 4: a rectangle of pairs with a common midset.} The group $V$ is countable, since \v{C}ech
cohomology of a compact metric space is a direct limit over a countable cofinal sequence of finite
open covers with finite nerves. For $\alpha\in V$ let $Z_\alpha=\{t:\ \varepsilon_t(\alpha)\ne
0\}$. Each $Z_\alpha$ is closed in $T$: if $\alpha|_{K_t}=0$, then by tautness $\alpha$ vanishes on
a neighbourhood of $K_t$, which contains $K_s$ for $s$ near $t$ by Lemma~\ref{lem:stability}. By
Step~2 the sets $Z_\alpha$ cover $T$, which is a Baire space (an open subset of a compact metric
space). So some $Z_\alpha$ has nonempty interior, which contains a product $U\times U'$ of disjoint
nonempty open sets. For any $\beta\in V$ the set $\{t:\ \varepsilon_t(\beta)=0\}$ is open (by the
same tautness argument), and on $\intr Z_\alpha$ so is
$\{t:\ \varepsilon_t(\beta)=1\}=\{t:\ \varepsilon_t(\beta+\alpha)=0\}$. Thus
$t\mapsto\varepsilon_t(\beta)$ is locally constant on $\intr Z_\alpha$, for every $\beta$. Since
$U\ne X$ is a nonempty open subset of the continuum $X$, it contains a nondegenerate subcontinuum
$A$ (boundary bumping, \cite[Chapter~V]{Nadler}). Fix $b\in U'$. On the connected set
$A\times\{b\}$ every functional $\varepsilon_t(\beta)$ is constant, so all pairs $(c,b)$, $c\in A$,
define the same functional, and by Step~3 they have the same midset $K$.

\emph{Step 5: the contradiction.} Choose distinct $a,a'\in A$. For $z\in K$ we have
$d(z,a)=d(z,b)=d(z,a')$, so $K\subset M(a,a')$ and, by the argument of Step~3, $K=M(a,a')$. Every
point $c\in A$ is a site of the pair $(c,b)$ with midset $K$, so $A\cap K=\varnothing$. But
$f_{(a,a')}$ is negative at $a$ and positive at $a'$, so by connectedness of $A$ it vanishes
somewhere in $A$, i.e.\ $M(a,a')=K$ meets $A$. This contradiction shows $\dim X=k+1$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{fig04.pdf}
\caption{The proof of Theorem~A. Left: Baire category in the space of pairs produces an open
rectangle $U\times U'$ on which one class $\alpha$ evaluates to $1$ on every midset, so that each
fixed class has locally constant evaluation there. Right: for a subcontinuum $A\subset U$ (blue)
and a site $b\in U'$, all pairs $(c,b)$, $c\in A$, have the same midset $K$. Then $K=M(a,a')$ for
$a,a'\in A$, so $K$ must meet the connected set $A$ between $a$ and $a'$ (dashed), although $A$
consists of sites of pairs with midset $K$ and therefore misses $K$.}\label{fig:thmA}
\end{figure}

\subsection{The carrier lemma}\label{ss:carrier}
\emph{Idea.} A nonzero top class must be ``carried'' by all of $X$ (\figref{fig:carrier}). If it
were carried by a smaller closed set $Y$ and an observer $z$ lay outside $Y$, then two points of
$Y$ at equal distance from $z$ would give a midset through $z$ that cuts $Y$ into two proper pieces
glued along a \emph{punctured} midset; a punctured sphere has no top cohomology, so the class could
not survive the cut. Once the class is global, the midset itself detects it, which makes the top
group one-dimensional and restores the exchange argument in degree $n-1$.

\begin{lemma}[carrier lemma]\label{lem:carrier}
Let $F$ be a field.
\begin{enumerate}
\item[(a)] Every class in $\Ch^n(X;F)$ restricts to zero on every proper closed subset of $X$, and
every proper closed subset $C$ has $\Ch^n(C;F)=0$.
\end{enumerate}
If moreover $\Ch^n(X;F)\ne 0$, then:
\begin{enumerate}
\item[(b)] $\Ch^n(X;F)\cong F$; and
\item[(c)] $\Ch^{n-1}(X;F)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Let $c\ne 0$ and let $C$ be any closed set with $c|_C\ne 0$. The closed sets
$Y\subset C$ with $c|_Y\ne 0$, ordered by inclusion, satisfy the hypothesis of Zorn's lemma: if
$c$ vanished on the intersection of a chain, then by continuity (C2) it would vanish on some member
of the chain. So there is a minimal closed $Y\subset C$ with $c|_Y\ne 0$. Suppose $z\in X\setminus
Y$. The function $d(z,\cdot)$ is not injective on $Y$: otherwise $Y$ embeds in $\R$, so
$\dim Y\le 1$ and $\Ch^n(Y;F)=0$ by (C3) because $n\ge 2$, contradicting $c|_Y\ne 0$. Choose
distinct $a,b\in Y$ with $d(z,a)=d(z,b)$ and put $t=(a,b)$. Then $Y\cap D_t^-$ and $Y\cap D_t^+$
are proper closed subsets of $Y$ (they miss $b$ and $a$ respectively), so $c$ vanishes on both by
minimality. Their intersection $Y\cap K_t$ is a proper compact subset of $K_t\cong S^{n-1}$, since
it misses $z\in K_t$, so $\Ch^{n-1}(Y\cap K_t;F)=0$ by (C4). The Mayer--Vietoris sequence for
$Y=(Y\cap D_t^-)\cup(Y\cap D_t^+)$,
\[
\Ch^{n-1}(Y\cap K_t)\to\Ch^n(Y)\to\Ch^n(Y\cap D_t^-)\oplus\Ch^n(Y\cap D_t^+),
\]
shows $c|_Y=0$, a contradiction. Hence $Y=X$, so $C=X$. Thus a nonzero class vanishes on every
proper closed subset. Since $\dim X=n$ (Lemma~\ref{lem:dim}), by (C3) restriction
$\Ch^n(X)\to\Ch^n(C)$ is surjective, hence $\Ch^n(C)=0$ for proper closed $C$.

\emph{(b)} Fix $t$. In the Mayer--Vietoris sequence for $X=D_t^-\cup D_t^+$,
\[
\Ch^{n-1}(D_t^-)\oplus\Ch^{n-1}(D_t^+)\to\Ch^{n-1}(K_t)\xrightarrow{\ \delta\ }\Ch^n(X)\to
\Ch^n(D_t^-)\oplus\Ch^n(D_t^+),
\]
the last map is zero by (a), because the closed sides are proper. So $\delta$ is onto, and since
$\Ch^{n-1}(K_t;F)\cong F$ and $\Ch^n(X)\ne 0$, $\delta$ is an isomorphism and $\Ch^n(X;F)\cong F$.

\emph{(c)} Since $\delta$ is injective, the first map displayed in (b) is zero. The preceding part
of the sequence is
$\Ch^{n-2}(K_t)\to\Ch^{n-1}(X)\to\Ch^{n-1}(D_t^-)\oplus\Ch^{n-1}(D_t^+)$. For $n\ge 3$,
$\Ch^{n-2}(K_t)=0$; for $n=2$, the map from $\Ch^0$ of the sides onto $\Ch^0(K_t)\cong F$ is
surjective because $K_t$ is connected, so the connecting map is zero. In both cases restriction
$\rho_t:\Ch^{n-1}(X)\to\Ch^{n-1}(D_t^-)\oplus\Ch^{n-1}(D_t^+)$ is an isomorphism for every $t$, and
Lemma~\ref{lem:vanishing} gives $\Ch^{n-1}(X;F)=0$.
\end{proof}

Part (a) holds, with the same proof, for every coefficient group; only (b) and (c) use that $F$ is
a field and that $\Ch^n(X;F)\ne 0$.

\begin{figure}[ht]
\centering
\includegraphics{fig05.pdf}
\caption{The carrier lemma. A minimal support $Y$ of a top class, an observer $z\notin Y$, and two
points $a,b\in Y$ equidistant from $z$. The midset $K_t$ cuts $Y$ along $Y\cap K_t$ (red), which
misses $z$; the Mayer--Vietoris sequence then kills the class on $Y$.}\label{fig:carrier}
\end{figure}

\subsection{No low-dimensional open patches}\label{ss:patches}
\emph{Role.} For $n=2$ the next lemma says that $X$ has no open arc (no ``free arc''), which is
used to see that the maximal simplices of a polyhedron are triangles and that distance functions
are not injective on open sets.

\begin{lemma}\label{lem:patches}
No nonempty open subset of $X$ is homeomorphic to $\R^j$ with $1\le j\le n-1$.
\end{lemma}

\begin{proof}
Let $O\subset X$ be open with $O\cong\R^j$, and choose distinct sites $a,b\in O$. Since $f_{(a,b)}$
changes sign on the connected set $O$, the midset $K=M(a,b)$ meets $O$. The set $K\cap O$ is a
nonempty open subset of the $(n-1)$-manifold $K$, so $\dim(K\cap O)=n-1$. If $j<n-1$ this
contradicts $\dim(K\cap O)\le\dim O=j$. If $j=n-1$, invariance of domain shows that $K\cap O$ is
open in $O$; it is also closed in $O$, so $K\cap O=O$ by connectedness, contradicting
$a\in O\setminus K$.
\end{proof}

\subsection{No separation by two points (circle midsets)}\label{ss:twopoint}
\emph{Origin.} The next lemma is the two-point separator mechanism of Loveland
\cite[proof of Theorem~3.2]{Loveland77}; we include it because the precise form is used in
Sections~\ref{sec:graph} and~\ref{sec:surfaces}, where $X$ must be a Peano continuum without cut
points.

\begin{lemma}\label{lem:twopoint}
Let $n=2$. No set of at most two points disconnects $X$.
\end{lemma}

\begin{proof}
Suppose $E$ has at most two points and $X\setminus E=A\sqcup B$ with $A,B$ nonempty and open.
Since $X\setminus E$ is open in $X$, so are $A$ and $B$.

\emph{Step 1: a midset with points in both parts.} By local connectedness
(Section~\ref{ss:lc}) there is a nonempty connected open $V\subset A$; it has more than one point,
because $X$ is a continuum and has no isolated points. Take $z\in B$. The function $d(z,\cdot)$ is
not injective on $V$. Otherwise choose an arc $\alpha\subset V$ (connected open subsets of a Peano
continuum are arcwise connected); the injective function $d(z,\cdot)$ maps $\alpha$
homeomorphically onto an interval $[r_1,r_2]$, and by injectivity on $V$ the set
$V\cap d(z,\cdot)^{-1}((r_1,r_2))$ is exactly the interior of $\alpha$. This is an open arc in $X$,
contrary to Lemma~\ref{lem:patches}. So there are distinct $a,b\in V$ with $z\in M(a,b)$. The
circle $M(a,b)$ also meets $V\subset A$ (the sign of $f_{(a,b)}$ changes on $V$).

\emph{Step 2: the separating set has two points.} A circle meeting both $A$ and $B$ must meet $E$
in at least two points, because a circle minus one point is connected. So $E=\{p,q\}$ with
$p,q\in M(a,b)$, and the component of $M(a,b)\setminus\{p,q\}$ containing $z$ is an open arc in
$B$ with endpoints $p$ and $q$. The other component of $M(a,b)\setminus\{p,q\}$ is then an open arc
from $p$ to $q$ that contains the points of $M(a,b)$ in $V\subset A$, so it lies in $A$.

\emph{Step 3: the midset of $p$ and $q$.} Along the closure of each of these two arcs, $f_{(p,q)}$
is negative at $p$ and positive at $q$, so $M(p,q)$ meets both $B$ and $A$. But $M(p,q)$ is
connected and misses its sites $p,q$, so it lies in $X\setminus E=A\sqcup B$ and meets both parts,
a contradiction.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{fig06.pdf}
\caption{Left: an open patch of dimension $n-1$ would be swallowed by a midset. Right: if two
points $p,q$ separated $X$, a midset through an observer $z\in B$ would contain arcs from $p$ to
$q$ in both parts, and then the connected midset $M(p,q)$ would be forced into both parts without
passing through $p$ or $q$.}\label{fig:patches}
\end{figure}

\section{Closed manifolds}\label{sec:manifolds}

\subsection{The fundamental group}\label{ss:pi1}
\emph{Idea.} The next lemma is the exchange argument of Lemma~\ref{lem:vanishing} with the
fundamental group in place of cohomology. A midset is simply connected when $n\ge 3$, so a thin
neighbourhood of it carries no loops of $X$ and van Kampen's theorem splits $\pi_1(X)$ into the
loops of the two sides (\figref{fig:pi1}). Exchanging the sites shows that the two factors are
conjugate, and conjugate free factors are trivial. The hypothesis of semilocal simple connectivity
is used only to have a universal cover, in which a simply connected midset lifts.

\begin{lemma}\label{lem:pi1}
Suppose $n\ge 3$ and $X$ is semilocally simply connected. Then $\pi_1(X)=1$.
\end{lemma}

\begin{proof}
$X$ is connected (Lemma~\ref{lem:connected}), locally path connected (Section~\ref{ss:lc}) and
semilocally simply connected, so it has a universal covering $\pi:\widetilde X\to X$
\cite[pp.~63--65]{Hatcher}. Subgroups of $\pi_1(X,x_0)$ are transported to other base points along
paths; this changes them only by conjugation, so conjugacy classes of subgroups do not depend on
the base point. Write $G=\pi_1(X)$.

\emph{Step 1: midsets have neighbourhoods with trivial loops.} Fix $t$. Since $K_t\cong S^{n-1}$ is
path connected, locally path connected and simply connected, the inclusion
$K_t\hookrightarrow X$ lifts to a map $\iota:K_t\to\widetilde X$
\cite[Proposition~1.33]{Hatcher}; as $\pi\circ\iota$ is injective, $\iota$ is a continuous
injection of a compact space into a Hausdorff space, hence an embedding onto a compact set $S$ with
$\pi|_S$ injective. The set
$R=\{(x,y)\in\widetilde X^2:\ x\ne y,\ \pi(x)=\pi(y)\}$ is closed: near a diagonal point use an
evenly covered neighbourhood on which $\pi$ is injective, and near a point $(x,y)$ with
$\pi(x)\ne\pi(y)$ use preimages of disjoint neighbourhoods. Since the compact set $S\times S$ lies
in the open set $\widetilde X^2\setminus R$, the tube lemma for compact sets
\cite[Section~26, Exercise~9]{Munkres} gives open sets $V_1,V_2\supset S$ with
$V_1\times V_2\cap R=\varnothing$; put $V=V_1\cap V_2$. Then $\pi|_V$ is an injective open
continuous map, hence a homeomorphism onto the open set $\pi(V)\supset K_t$. A loop in $\pi(V)$ is
the image of a loop in $V$ (apply $(\pi|_V)^{-1}$), so it lifts to a closed loop in $\widetilde X$
and is null-homotopic in $X$. For any prescribed open $W\supset K_t$, let $N$ be the component of
$\pi(V)\cap W$ containing the connected set $K_t$; it is open (as $X$ is locally connected) and
path connected (Section~\ref{ss:lc}), and all its loops are trivial in $G$. Call such an $N$
\emph{admissible} for $t$.

\emph{Step 2: a free product decomposition.} Let $N$ be admissible, choose $x_0\in N$, and put
$A^\pm=N\cup U_t^\pm$. These are open, cover $X$ (since $K_t\subset N$), and meet exactly in $N$.
They are path connected: from a point of $U_t^+$ follow a path towards a point of $K_t$ and stop at
its first zero of $f_t$; until then the path stays in $U_t^+$, and the endpoint is in $N$. Van
Kampen's theorem \cite[Theorem~1.20]{Hatcher}, with base point $x_0\in A^-\cap A^+$, shows that
$\pi_1(A^-)*\pi_1(A^+)\to G$ is onto with kernel the normal closure of the elements
$i^-(\omega)i^+(\omega)^{-1}$, $\omega\in\pi_1(N,x_0)$. Since every $i^\pm(\omega)$ already maps to
$1$ in $G$, this kernel equals the normal closure of all $i^-(\omega)$ and all $i^+(\omega)$. Hence
$G\cong Q^-*Q^+$, where $Q^\pm$ is the quotient of $\pi_1(A^\pm,x_0)$ by the normal closure of the
image of $\pi_1(N,x_0)$. Factors embed in a free product, so $Q^\pm$ maps isomorphically onto
$G^\pm_t=\operatorname{im}(\pi_1(A^\pm,x_0)\to G)$, and $G=G^-_t*G^+_t$ is an internal free
product.

\emph{Step 3: independence of choices.} If $N'\subset N$ is also admissible and $x_0\in N'$, the
corresponding subgroups satisfy ${G'}^\pm_t\subset G^\pm_t$, and both pairs give free product
decompositions of $G$. Let $r^-:G\to G^-_t$ be the retraction killing $G^+_t$. Since $G$ is
generated by ${G'}^-_t\cup{G'}^+_t$, its image $G^-_t$ is generated by
$r^-({G'}^-_t)\cup r^-({G'}^+_t)={G'}^-_t\cup\{1\}$, so ${G'}^-_t=G^-_t$; similarly for $+$. Two
admissible neighbourhoods are compared through the component of their intersection containing
$K_t$, which is admissible. So the ordered pair of conjugacy classes $([G^-_t],[G^+_t])$ depends
only on $t$.

\emph{Step 4: local constancy.} Let $N$ be admissible for $t$. The compact sets
$(X\setminus N)\cap D_t^\pm$ lie in $U_t^\pm$, because $K_t\subset N$. By
Lemma~\ref{lem:stability}, for $s$ near $t$ they lie in $U_s^\pm$, and $K_s\subset N$; so $f_s$
has the same sign as $f_t$ on $X\setminus N$. Choose $N_s\subset N$ admissible for $s$ and a base
point $x_0\in N_s$. Then $U_s^\pm\subset N\cup U_t^\pm$, so $A^\pm_s\subset A^\pm_t$ and
$G^\pm_s\subset G^\pm_t$. The retraction argument of Step~3 gives equality. Thus the pair of
conjugacy classes is locally constant on $T$.

\emph{Step 5: exchange.} Along the path of Lemma~\ref{lem:exchange-path} the pair is constant,
while $U_{\tau t}^\mp=U_t^\pm$ gives $G^\mp_{\tau t}=G^\pm_t$ for the same $N$ and base point.
Hence $G^-_t$ is conjugate to $G^+_t$, say $gG^-_tg^{-1}=G^+_t$. Apply the retraction $r^-$ of
Step~3: for $h\in G^-_t$, $r^-(g)\,h\,r^-(g)^{-1}=r^-(ghg^{-1})=1$, so $h=1$. Thus $G^-_t=1$, hence
$G^+_t=1$ and $G=1$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{fig07.pdf}
\caption{The fundamental group argument. A neighbourhood $N$ of a simply connected midset all of
whose loops die in $X$ splits $\pi_1(X)$ as a free product of the images of the two sides;
exchanging the sites shows the factors are conjugate.}\label{fig:pi1}
\end{figure}

\subsection{Theorem B}\label{ss:thmB}
\emph{Idea.} For surfaces, a closed surface carries a mod-$2$ fundamental class, so the carrier
lemma applies and kills the first cohomology; the only closed connected surface with vanishing
mod-$2$ first cohomology is the sphere. For $n\ge 3$ the exchange argument kills $\pi_1$ and the
middle cohomology, Poincar\'e duality kills the rest, and the topological Poincar\'e conjecture
finishes. The manifold hypothesis is used for the passage from covering dimension to the dimension
of the manifold, for the mod-$2$ fundamental class, for local contractibility and the homotopy type
of a CW complex, for Poincar\'e duality, and for the final recognition. Section~\ref{sec:further}
shows which of these steps survive for ANRs and homology manifolds.

\begin{theorem}[Theorem~B]\label{thm:manifolds}
Let $n\ge 2$. A nondegenerate closed topological manifold $X$ (of unspecified dimension, not
assumed connected) with a compatible metric whose midsets are homeomorphic to $S^{n-1}$ is
homeomorphic to $S^n$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:connected}, $X$ is connected, and by Lemma~\ref{lem:dim} its covering dimension
is $n$; since a topological $m$-manifold has covering dimension $m$
\cite[Chapter~IV]{HurewiczWallman}, $X$ is an $n$-manifold.

\emph{The case $n=2$.} A closed connected surface is $\F_2$-orientable and has
$H_2(X;\F_2)\cong\F_2$ \cite[Theorem~3.26]{Hatcher}, hence $H^2(X;\F_2)\cong\F_2$ by the universal
coefficient theorem over a field; \v{C}ech and singular cohomology agree on $X$
(Section~\ref{ss:cohomology}), so $\Ch^2(X;\F_2)\ne 0$. The carrier lemma
(Lemma~\ref{lem:carrier}(c), with $n=2$ and $F=\F_2$) gives $\Ch^1(X;\F_2)=0$. Every closed
connected surface other than $S^2$ has nonzero first cohomology with $\F_2$ coefficients (the
torus, the connected sums of tori, the projective plane and the connected sums of projective planes
all do), so the classification of closed surfaces gives $X\cong S^2$.

\emph{The case $n\ge 3$.}
\begin{enumerate}
\item A manifold is locally contractible, hence semilocally simply connected, so $\pi_1(X)=1$ by
Lemma~\ref{lem:pi1}; in particular $X$ is orientable \cite[Proposition~3.25]{Hatcher}.
\item By Lemma~\ref{lem:vanishing}, $\Ch^i(X;L)=0$ for $1\le i\le n-2$ and every abelian group
$L$, and \v{C}ech and singular cohomology agree on $X$ (Section~\ref{ss:cohomology}). Take
$L=H_i(X;\Z)$. By the universal coefficient theorem \cite[Theorem~3.2]{Hatcher} the map
$H^i(X;L)\to\operatorname{Hom}(H_i(X;\Z),L)$ is surjective, so the identity of $L$ is zero. Hence
$H_i(X;\Z)=0$ for $1\le i\le n-2$.
\item Poincar\'e duality \cite[Theorem~3.30]{Hatcher} gives
$H_{n-1}(X;\Z)\cong H^1(X;\Z)\cong\operatorname{Hom}(H_1(X;\Z),\Z)=0$ and
$H_n(X;\Z)\cong H^0(X;\Z)\cong\Z$; and $H_i(X;\Z)=0$ for $i>n$
\cite[Proposition~3.29]{Hatcher}.
\item A compact manifold has the homotopy type of a CW complex $Y$
\cite[Corollary~A.12]{Hatcher}. By the Hurewicz theorem \cite[Theorem~4.32]{Hatcher} applied
successively, $Y$ is $(n-1)$-connected and the Hurewicz map $\pi_n(Y)\to H_n(Y;\Z)\cong\Z$ is an
isomorphism. A generator $f:S^n\to Y$ therefore satisfies $f_*[S^n]=\pm$ a generator, so $f$
induces an isomorphism on integral homology in all degrees, and Whitehead's theorem
\cite[Corollary~4.33]{Hatcher} shows that $f$ is a homotopy equivalence. Thus $X\simeq S^n$.
\item By the topological Poincar\'e conjecture, a closed manifold homotopy equivalent to $S^n$ is
homeomorphic to $S^n$. For $n\ge 5$ this is Newman's theorem \cite[Theorem~7]{Newman}, applicable
because $X$ is $(n-1)$-connected; for $n=4$ it is Freedman's theorem
\cite[Theorem~1.6]{Freedman}; for $n=3$, $X$ is triangulable \cite[Section~35]{Moise}, PL
$3$-manifolds are smoothable \cite{Munkres60}, and Perelman's theorem
\cite[Corollary~0.2(a)]{MorganTian} gives $X\cong S^3$.\qedhere
\end{enumerate}
\end{proof}

\section{Three-page books and polyhedra}\label{sec:books}

\subsection{No three-page book}\label{ss:book}
A \emph{three-page book} is the union of three closed rectangles (\emph{pages}) identified along
one common edge (the \emph{spine}) and otherwise disjoint. Any two pages form a closed disc, and
the spine lies in the interior of that disc except for its two endpoints.

\emph{Idea.} Inside a disc, a curve that separates opposite signs cannot leave the disc at a single
point without letting the two signs meet. At the spine of a book, the midset of two sites on the
spine would have to stay in each of the three discs formed by two pages, hence in the spine itself;
then the zero set on the spine would extend beyond a maximal zero component (\figref{fig:book}).
The cohomological form of ``cannot leave the disc'' (Step~1) is needed because the disc is not
open in $X$: the midset may escape through the interior of the disc into the third page.

\begin{lemma}\label{lem:book}
If $n=2$, no compact subset of $X$ is a three-page book.
\end{lemma}

\begin{proof}
\emph{Step 1: a disc observation.} Let $\varphi:X\to\R$ be continuous with zero set a circle $K$.
Let $D\subset X$ be an embedded closed disc, and let $I\subset K\cap\intr D$ be a closed arc or a
point such that every neighbourhood of $I$ in $D$ contains points where $\varphi>0$ and points where
$\varphi<0$. (Here $\intr D$ is the interior of the disc $D$, which need not be open in $X$.) We
claim: some neighbourhood of $I$ in $K$ lies in $D$.

Suppose not. Since $I$ is a point or a proper closed arc of the circle $K$ and is disjoint from the
compact set $\partial D$, we may choose an open arc $J$ of $K$ containing $I$ with
$\overline J\cap\partial D=\varnothing$. Use interval coordinates on $J$. Since $J$ is a
neighbourhood of $I$ in $K$, it does not lie in $D$; choose $y\in J\setminus D$ (so $y\notin I$),
and a point $y'\in J$ on the other side of $I$. The open arc $V\subset J$ between $y$ and $y'$
contains $I$, its closure $\overline V\subset J$ misses $\partial D$, and its endpoint $y$ lies in
$K\setminus D$. Glue a second disc to $D$ along $\partial D$ to obtain an auxiliary sphere
$\Sigma\supset D$, and set
\[
E=\partial D\cup(D\cap K),\qquad E'=\partial D\cup\bigl(D\cap(K\setminus V)\bigr),\qquad
B=D\cap\overline V.
\]
Then $E=E'\cup B$, $\Ch^1(B;\F_2)=0$ (a compact subset of an arc), and
$E'\cap B=D\cap(\overline V\setminus V)$ has at most one point. The Mayer--Vietoris sequence of
$E=E'\cup B$ shows that restriction $\Ch^1(E;\F_2)\to\Ch^1(E';\F_2)$ is an isomorphism. By
naturality of Alexander duality (C4), $\tilde H_0(\Sigma\setminus E)\to\tilde H_0(\Sigma\setminus
E')$ is an isomorphism: points in different components of $\Sigma\setminus E$ remain in different
components of $\Sigma\setminus E'$.

Now $I\subset V$ misses $E'$. The component of $\Sigma\setminus E'$ containing $I$ is open in
$\Sigma$, so it contains a neighbourhood of $I$ in $D$, and hence points
$x_\pm\in\intr D\setminus K$ with $\pm\varphi(x_\pm)>0$. They lie in one component of
$\Sigma\setminus E'$, hence in one component of $\Sigma\setminus E$. But $\Sigma\setminus E$ is the
disjoint union of the open cap $\Sigma\setminus D$ and $\intr D\setminus K$, so a path from $x_+$
to $x_-$ in $\Sigma\setminus E$ stays in $\intr D\setminus K$, where $\varphi$ has no zero. This
contradicts the intermediate value theorem.

\emph{Step 2: a zero component approached by both signs.} Suppose a book with spine $\sigma$ lies in
$X$. Choose sites $a,b$ in the interior of $\sigma$, let $t=(a,b)$, and let $[a,b]\subset\sigma$ be
the segment between them. Let $\Pi^+=\{f_t>0\}\cap[a,b]$ and $\Pi^-=\{f_t<0\}\cap[a,b]$; then
$a\in\Pi^-$, $b\in\Pi^+$. If $\overline{\Pi^+}\cap\overline{\Pi^-}\ne\varnothing$, a common point is
a zero, and the component $I$ of $K_t\cap[a,b]$ containing it is approached by both signs.
Otherwise let $p_0=\min\overline{\Pi^+}$ and $n_0=\max(\overline{\Pi^-}\cap[a,p_0])$. Then
$n_0<p_0$ and $f_t(n_0)=f_t(p_0)=0$ (a nonzero value would persist on a neighbourhood and
contradict the choice of $p_0$ or $n_0$), and $f_t=0$ on $[n_0,p_0]$, since a point of $(n_0,p_0)$
with nonzero value would lie in $\overline{\Pi^+}$ before $p_0$ or in $\overline{\Pi^-}$ after
$n_0$. Points of $\Pi^-$ accumulate at $n_0$ from the left and points of $\Pi^+$ at $p_0$ from the
right, so $I=[n_0,p_0]$ is a component of $K_t\cap[a,b]$ approached by both signs. In both cases
$I\subset(a,b)$.

\emph{Step 3: three discs.} For each pair of pages their union is a disc containing $I$ in its
interior, and every neighbourhood of $I$ in it meets both signs (already along the spine). By
Step~1, applied to $\varphi=f_t$, a neighbourhood of $I$ in $K_t$ lies in each of the three discs,
hence in their intersection $\sigma$. Since $I$ is a point or a proper subarc of the circle $K_t$,
this neighbourhood contains an arc $J_0\subset\sigma$ of zeros with $I$ in its relative interior.
Its intersection with $(a,b)$ contains a connected set of zeros strictly larger than $I$,
contradicting the choice of $I$ as a component of $K_t\cap[a,b]$.
\end{proof}

\subsection{Polyhedra with a top class}\label{ss:polyhedra-top}
\emph{Idea.} The local exclusions (no free arcs, no books) and the carrier lemma reduce a
polyhedron to a pseudo-surface with Euler characteristic two: a closed surface $S$ in which finitely
many points may have been identified. Then $2=\chi(X)=\chi(S)-\sum_v(c_v-1)\le 2$, with equality
only if no identification occurs.

\begin{figure}[ht]
\centering
\includegraphics{fig08.pdf}
\caption{Left: a three-page book with a zero component $I$ of the comparison function on the spine
$\sigma$. Right: the disc observation. If the midset (purple) left the disc $D$ near $I$ through an
arc $\overline V$ (red), Alexander duality in the capped sphere would allow the two sides to be
joined inside $D$.}\label{fig:book}
\end{figure}

\begin{corollary}\label{cor:pseudo}
Let $n=2$. If $X$ is homeomorphic to a finite polyhedron and $\Ch^2(X;\F_2)\ne 0$, then
$X\cong S^2$.
\end{corollary}

\begin{proof}
Fix a triangulation.
\begin{enumerate}
\item By Lemma~\ref{lem:dim}, $\dim X=2$, so there are no simplices of dimension $\ge 3$.
\item Every maximal simplex is a triangle. A maximal edge would have interior open in $X$ and
homeomorphic to $\R$, contrary to Lemma~\ref{lem:patches}; a maximal vertex would be isolated,
impossible in a continuum.
\item Every edge lies in at most two triangles: three triangles on a common edge contain a
three-page book, excluded by Lemma~\ref{lem:book}.
\item On a finite complex \v{C}ech cohomology is simplicial cohomology, and over a field
$\Ch^2(Y;\F_2)$ is the dual of the finite-dimensional space $H_2(Y;\F_2)$ for every subcomplex
$Y$. Since there are no $3$-simplices, $H_2(Y;\F_2)$ is the space of simplicial $2$-cycles of $Y$.
So there is a nonzero mod-$2$ $2$-cycle $z$ on $X$. Its support (the union of the triangles with
coefficient $1$) is all of $X$: otherwise it is a proper subcomplex $Y$ with $H_2(Y;\F_2)\ne 0$,
hence $\Ch^2(Y;\F_2)\ne 0$, contrary to Lemma~\ref{lem:carrier}(a). So every triangle has
coefficient $1$, and as $z$ is a cycle each edge lies in an even number of triangles, hence (by 2
and 3) in exactly two.
\item The triangles are connected through common edges. Indeed, the sum of the triangles in one
adjacency class is a $2$-cycle, because the two triangles at any edge belong to the same class; if
there were two classes, it would be a nonzero cycle supported on a proper subcomplex.
\item The link of a vertex $v$ is a graph whose vertices are the edges at $v$ and whose edges are
the triangles at $v$; every vertex has degree two, so the link is a disjoint union of $c_v\ge 1$
circles. Replace $v$ by $c_v$ vertices $(v,C)$, one for each link component $C$, attaching each
edge and triangle at $v$ to the copy whose link component contains it. This changes only the
vertex set, so the resulting complex $S$ has $\chi(S)=\chi(X)+\sum_v(c_v-1)$. The link of $(v,C)$
in $S$ is the circle $C$, and every edge of $S$ lies in two triangles, so $S$ is a closed surface;
it is connected by 5, and $X$ is the quotient of $S$ identifying the copies of each vertex
(\figref{fig:resolve}).
\item By Lemma~\ref{lem:carrier}, the mod-$2$ Betti numbers of $X$ are $1,0,1$, so $\chi(X)=2$.
Since $\chi(S)\le 2$ for a connected closed surface, every $c_v=1$; then $X=S$ is a closed surface
with $\chi=2$, so $X\cong S^2$.\qedhere
\end{enumerate}
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{fig09.pdf}
\caption{Resolving a singular vertex of a pseudo-surface. Each vertex whose link has $c_v$ circles
is replaced by $c_v$ vertices; the Euler characteristic increases by $c_v-1$.}\label{fig:resolve}
\end{figure}

\section{Excluding a boundary chart}\label{sec:boundary}

Throughout this section $n=2$, and $T=X^2\setminus\Delta$ is the space of pairs. A \emph{plane
chart} is an open subset of $X$ homeomorphic to $\R^2$. A \emph{boundary chart} is an open subset
of $X$ homeomorphic to a relatively open neighbourhood of a boundary point in the closed
half-plane. Every arc in a plane chart is locally flat (Schoenflies), so near each of its interior
points it is a diameter of a small disc in suitable coordinates; the two halves of such a disc are
the \emph{local sides} of the arc. A strand of $K_t$ in a plane chart is \emph{same-sign} if $f_t$
has the same strict sign on both local sides, and \emph{sign-changing} otherwise.

\emph{Role.} The next lemma says that a closed arc that lies in the midset of every pair of nearby
sites cannot separate $X$ (\figref{fig:shared}). It will be used to exclude arcs that cut off a
``pocket'' along the free boundary of a half-plane chart.

\begin{lemma}[shared arcs]\label{lem:shared}
Let $V\subset X$ be path connected and contain a topological circle. If a closed arc $C$ is
contained in $M(v,w)$ for all distinct $v,w\in V$, then $X\setminus C$ is path connected.
\end{lemma}

\begin{proof}
First, $V\cap C=\varnothing$, since a site is not on its own midset. Let $z\in X\setminus C$. The
continuous function $v\mapsto d(z,v)$ is not injective on the circle in $V$, so $z\in M(v,w)$ for
some distinct $v,w\in V$. This midset is a circle containing the arc $C$, so $M(v,w)\setminus C$ is
an open arc; it contains $z$, and it meets $V$ because $f_{(v,w)}$ changes sign along a path in $V$
from $v$ to $w$ (and the zero found there is not in $C$). Thus every $z$ can be joined to $V$
within $X\setminus C$, and $V$ itself is path connected.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{fig10.pdf}
\caption{The shared-arc lemma. If an arc $C$ lies in every midset of sites from $V$, then every
observer $z$ lies on such a midset, which joins $z$ to $V$ along the open arc
$M(v,w)\setminus C$.}\label{fig:shared}
\end{figure}

\subsection{Continuous parametrizations and local rigidity}\label{ss:rigidity}
\emph{Role.} Midsets carry no canonical parametrization. Descriptive set theory provides
parametrizations that vary continuously along a dense $G_\delta$ set of pairs, and a single map $g$
that ``winds once'' around all nearby midsets. The last assertion of the next lemma converts
winding numbers of maps on open sets into invariants that are locally constant in the pair.

\begin{lemma}\label{lem:param}
There is a dense $G_\delta$ set $G\subset T$ and maps $e_t:S^1\to K_t$, $t\in G$, which are
homeomorphisms and depend continuously on $t\in G$ in the uniform topology. Each $t\in G$ has an
open rectangle $R\ni t$, an open set $N\supset\bigcup_{s\in R}K_s$, and a map $g:N\to S^1$ whose
restriction to every $K_s$, $s\in R$, has odd degree. (Degrees are taken mod~$2$, as in
Section~\ref{ss:cohomology}.) Moreover, for any map $q:D\to S^1$ defined on an open set
$D\subset X$, the parity of $\deg(q|_{K_s})$ is locally constant on $\{s\in R:\ K_s\subset D\}$.
\end{lemma}

\begin{proof}
\emph{Step 1: a continuous choice of parametrizations.} The embeddings $S^1\to X$ form a $G_\delta$
subset of $C(S^1,X)$, hence a Polish space $\mathcal E$: an embedding is a map with positive minimal
separation $d(e(\theta),e(\theta'))$ on each compact set of parameter pairs at circle distance at
least $1/m$, for all $m$. The relation $\{(t,e):\ e(S^1)\subset K_t\}\subset T\times\mathcal E$ is
closed, and since a circle contained in a circle equals it, it is the relation $e(S^1)=K_t$. All its
sections are nonempty. By the Jankov--von Neumann theorem it has a uniformizing function that is
measurable for the $\sigma$-algebra generated by analytic sets \cite[Theorem~18.1]{Kechris}; such
sets have the Baire property \cite[Theorem~21.6]{Kechris}, so the function is Baire measurable and
therefore continuous on a dense $G_\delta$ set $G$ \cite[Theorem~8.38]{Kechris} (a comeagre subset
of the Polish space $T$ contains a dense $G_\delta$).

\emph{Step 2: even degree is an open condition.} Let $q:D\to S^1$ and let $s\in T$ with
$K_s\subset D$ and $\deg(q|_{K_s})$ even, i.e.\ $q|_{K_s}$ induces zero on $\Ch^1(\cdot\,;\F_2)$.
Then $q|_{K_s}$ has a square root $r:K_s\to S^1$, $r^2=q|_{K_s}$, by the lifting criterion for the
double covering $z\mapsto z^2$ \cite[Proposition~1.33]{Hatcher}. Extend the two real coordinates of
$r$ by Tietze's theorem and normalize: this gives $\tilde r:W\to S^1$ on an open $W\supset K_s$
with $\tilde r|_{K_s}=r$. On a smaller open $W'\supset K_s$ the maps $\tilde r^2$ and $q$ are never
antipodal, so they are homotopic on $W'$ by the short-arc homotopy. By
Lemma~\ref{lem:stability}, $K_{s'}\subset W'$ for $s'$ near $s$, and then
$\deg(q|_{K_{s'}})=\deg(\tilde r^2|_{K_{s'}})$ is even.

\emph{Step 3: the map $g$.} Extend $e_t^{-1}:K_t\to S^1$ to an open neighbourhood $N$ of $K_t$ as in
Step~2 (this is $g$), and choose an open rectangle $R\ni t$ so small that $K_s$ lies in a compact
subset of $N$ for $s\in R$ and that, for every $s\in G\cap R$, the map $g\circ e_s$ is uniformly
close to $g\circ e_t=\mathrm{id}$, hence homotopic to it and of degree one; this uses continuity of
$s\mapsto e_s$ on $G$ at $t$. The set of $s\in R$ where $g|_{K_s}$ has even degree is open by Step~2
and misses the dense subset $G\cap R$ of $R$, so it is empty. Finally, the odd locus of $q$ is the
even locus of the map $q\bar g$, which is defined on $D\cap N$, so both parity loci are open.
\end{proof}

\begin{lemma}[grid lemma; {\cite[Lemma~2.9]{Almeida}}]\label{lem:grid}
Let $U,V$ be connected spaces and $E\subset U$, $F\subset V$ closed sets with $E\ne U$, $F\ne V$.
Then $(U\times V)\setminus(E\times F)$ is connected.
\end{lemma}

\begin{proof}
The set is the union of the rows $\{u\}\times V$ with $u\notin E$ and the columns $U\times\{v\}$
with $v\notin F$. Each row and each column is connected, and every row meets every column. Since
there is at least one row and one column, the union is connected.
\end{proof}

\emph{Idea.} At a same-sign strand the comparison function touches zero without changing sign, as
in the touches of \cite[Definition~5.3]{Almeida}. Nearby pairs therefore satisfy a one-sided
inequality between distances on a whole disc around the strand. For a generic observer the pairs at
which equality occurs form a ``grid'' $E\times F$ whose complement is connected
(\figref{fig:rigidity}), so a winding invariant cannot change, and a moving strand would change it.
Hence the strand is frozen. In contrast, a sign-changing strand moves freely, as in
Example~\ref{ex:round}.

\begin{lemma}[local rigidity]\label{lem:rigidity}
Let $t\in G$, let $O$ be a plane chart and $x\in K_t\cap O$. If the strand of $K_t$ through $x$ is
same-sign, then there are neighbourhoods $W\ni x$ in $O$ and $R\ni t$ in $T$ with
$K_s\cap W=K_t\cap W$ for all $s\in R$.
\end{lemma}

\begin{proof}
Suppose $f_t<0$ on both local sides. In the other case the same argument works with all
inequalities reversed (and, in Step~2, with $E$ the minimizers on $U$ and $F$ the maximizers on
$V$). Throughout, the rectangles are chosen inside the rectangle that Lemma~\ref{lem:param}
provides at $t$.

\emph{Step 1: a one-sided inequality on a rectangle.} Choose a compact parameter interval
$J\subset S^1$ around $e_t^{-1}(x)$ with $e_t(J)\subset O$, and a small closed disc $D_0\subset O$
cut into two halves by the strand and disjoint from $e_t(S^1\setminus\intr J)$. Arcs in the plane
are tame, so we may choose the homeomorphism $O\cong\R^2$ so that $e_t(J)$ is a straight segment,
and give $O$ the induced PL structure. Yagasaki's extension theorem
\cite[Theorem~1.1]{Yagasaki}, applied to the inclusion of this compact subpolyhedron, gives for
every embedding of the segment close to the inclusion an ambient homeomorphism of $O$ realizing
it, depending continuously on the embedding and equal to the identity at the inclusion. Applied to
$e_s\circ(e_t|_J)^{-1}$ for $s\in G$ near $t$, this gives homeomorphisms $h_s$ of $O$ with
$h_s\circ e_t|_J=e_s|_J$ and $h_s\to\mathrm{id}$ uniformly on compact sets. The rest of $K_s$,
namely $e_s(S^1\setminus\intr J)$, stays at a positive distance from $h_s(D_0)$ by uniform
convergence, so each of the two open halves of $h_s(D_0)$ misses $K_s$ and $f_s$ has constant sign
on it; since $f_s(h_s(w_\pm))\to f_t(w_\pm)<0$ for fixed witnesses $w_\pm$ in the two halves of
$D_0$, the sign is negative. As $h_s\to\mathrm{id}$ uniformly on $D_0$, the discs $h_s(D_0)$ contain
a fixed smaller open disc $W\ni x$ with compact closure in $\intr D_0$. Hence $f_s\le 0$ on $W$ for
all $s\in G$ near $t$, and by density and continuity on an open rectangle $R=U\times V\ni t$ with
connected factors:
\begin{equation}\label{eq:onesided}
d(z,u)\le d(z,v)\qquad(z\in W,\ (u,v)\in R).
\end{equation}
Shrinking $R$ (keeping connected factors, and inside the rectangle given by
Lemma~\ref{lem:param}), we may also fix a point $w\in O\setminus\overline W$ that lies on no
$K_s$, $s\in R$.

\emph{Step 2: generic observers.} Call $z\in W$ \emph{generic} if $d(z,\cdot)$ is constant on no
nonempty open subset of $X$. For each member of a countable base of $X$ (each member has at least
two points, as $X$ has no isolated points), the observers with constant distance on it form a closed
set contained in a midset of two of its points, a circle, which is nowhere dense in $W$. So generic
observers are residual in $W$. For any $z\in W$, since
$d(z,u)\le\sup_Ud(z,\cdot)\le\inf_Vd(z,\cdot)\le d(z,v)$, equality in \eqref{eq:onesided} at
$(u,v)$ forces $d(z,u)=\sup_Ud(z,\cdot)=\inf_Vd(z,\cdot)=d(z,v)$. So, when
$\sup_Ud(z,\cdot)=\inf_Vd(z,\cdot)$, equality holds precisely on the product $E\times F$ of the set
$E\subset U$ of maximizers of $d(z,\cdot)$ on $U$ and the set $F\subset V$ of minimizers on $V$;
when the two extremal values differ, equality is impossible and we set $E=F=\varnothing$. Both are
relatively closed and nowhere dense when $z$ is generic, since $d(z,\cdot)$ is constant on no open
set. By Lemma~\ref{lem:grid}, for generic $z$, $\{s\in R:\ z\notin K_s\}=R\setminus(E\times F)$ is
connected.

\emph{Step 3: a winding invariant.} The set $X\setminus O$ is nonempty and closed, and the quotient
$X/(X\setminus O)$ is the one-point compactification $O^+\cong S^2$ of $O$. Use a plane coordinate
on $S^2\setminus\{w\}$. For $z\in W\setminus K_s$ let $i_s(z)\in\Z/2$ be the winding number mod~$2$
of the image of $K_s$ around $z$ in this plane. It equals the degree parity of the direction map
$X\setminus\{w,z\}\to S^1$, $y\mapsto$ direction from $z$ to the image of $y$. By
Lemma~\ref{lem:param} it is locally constant in $s$ on $\{s\in R:\ z\notin K_s\}$; for generic $z$
this set is connected (Step~2), so $i_s(z)$ does not depend on $s$.

\emph{Step 4: rigidity.} For fixed $s$, $i_s$ is locally constant on $W\setminus K_s$ and changes by
one across any strand of $K_s$ in $W$. Indeed, take a closed straightening disc $\Delta\subset W$
which meets the projected loop in a single crosscut (a diameter in the straightening coordinates);
this is possible because the collapse is injective on $O$ and, $K_s$ being an embedded circle, near
each of its points $K_s\cap W$ is a single arc; centre $\Delta$ at a point of the strand. Replace
that crosscut by one of the two boundary arcs of $\Delta$ with the same endpoints. The modified loop
misses $\intr\Delta$, so its mod-$2$ index is constant on $\intr\Delta$. The mod-$2$ difference of
the two loops (as $1$-cycles) is the Jordan curve formed by the crosscut and the boundary arc, whose
index is $1$ on one side of the crosscut in $\Delta$ and $0$ on the other. Since mod-$2$ indices add,
$i_s$ takes opposite values on the two sides. Suppose $K_s\cap W\ne K_t\cap W$ for some $s\in R$,
and take $y\in W$ on one curve but not the other, say $y\in K_s\setminus K_t$. A small disc around
$y$ misses $K_t$ and meets $K_s$ in one strand. On this disc $i_t$ is constant and $i_s$ jumps
across the strand, but $i_s=i_t$ at all generic observers, which are dense on both sides. This is a
contradiction; the case $y\in K_t\setminus K_s$ is the same.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{fig11.pdf}
\caption{Local rigidity. Left: at a sign-changing strand the two local sides have opposite signs.
Centre: at a same-sign strand both sides have the same sign; such strands do not move under small
motions of generic sites. Right: the grid lemma. The pairs $(u,v)$ at which a generic observer lies
on the midset form a product $E\times F$ (red dots, schematically) of nowhere dense sets; every row
and every column off $E$ and $F$ (green) meets every other, so the complement is
connected.}\label{fig:rigidity}
\end{figure}

\subsection{The theorem}\label{ss:boundary-thm}
\emph{Idea.} Near a free edge, a midset that separates a site in the chart from a site near the
edge must reach the edge, and parity forces a touching (same-sign) strand to run from each half of
the edge into the chart. By local rigidity, all observers on touching strands have distance to the
site $a$ independent of small motions of $a$, and this forces distinct such observers to have
distinct distances to $a$. Two touching strands starting on the two halves of the edge, however,
both cross the level $h_a=\delta/2$ (\figref{fig:boundary}).

\begin{theorem}\label{thm:boundary}
If $n=2$, then $X$ contains no boundary chart.
\end{theorem}

\begin{proof}
Suppose a boundary chart exists. Inside it choose a closed half-disc $H$, with straight base $B$ on
the free edge and an artificial semicircle $S$, lying with its corners strictly inside the chart.
Let $O=H\setminus(B\cup S)$ be the open half-disc in the chart coordinates; it is a plane chart,
and $\partial H=B\cup S$ is its frontier. Let $p$ be the midpoint of $B$ and $\delta=d(p,S)>0$.
Choose points $l,p,r$ in this order on a subinterval of $B$ all of whose points are within
$\delta/8$ of $p$ (\figref{fig:boundary}).

\emph{Step 1: choosing a site.} Choose disjoint open discs $A,L,L'\subset O$ near $p,l,r$ such that
$d(a,p)<\delta/8$ for $a\in A$; such that for $(a,b)\in A\times L$ the signs of $f_{(a,b)}$ at $l$
and $p$ are strict and opposite; and similarly for $A\times L'$ at $p$ and $r$. This is possible
because the pair $(p,l)$ has $f_{(p,l)}(p)<0<f_{(p,l)}(l)$, and strict signs persist
(Lemma~\ref{lem:stability}). By the Kuratowski--Ulam theorem \cite[Theorem~8.41]{Kechris} there is
$a\in A$ whose section $G_a=\{b:\ (a,b)\in G\}$ is comeagre in both $L$ and $L'$. Fix this $a$.

\emph{Step 2: the components of a midset in the half-disc.} For $b\in G_a\cap(L\cup L')$ the circle
$\partial H=B\cup S$ meets $K_{(a,b)}$ at least twice, once on each of the two arcs of $\partial H$
between the two opposite-sign points. So $K_{(a,b)}\setminus O$ has at least two points; hence no
component of $K_{(a,b)}\cap O$ is the circle minus one point, and every component is an open arc,
closed in $O$ (a component of a closed set), whose closure is an arc with two distinct endpoints on
$\partial H$: a crosscut of $H$. Along such a component, being same-sign is locally constant, so
each component is either same-sign or sign-changing. Call the same-sign components, for all
$b\in G_a\cap(L\cup L')$, the \emph{collected arcs}.

\emph{Step 3: collected arcs consist of observers with locally constant distances.} Let
$A\supset A_1\supset A_2\supset\cdots$ be a decreasing base of open neighbourhoods of $a$ (all
contained in the plane chart $O$), and
\[
P_j(a)=\{z\in X:\ d(z,\cdot)\text{ is constant on }A_j\}.
\]
These sets increase with $j$, and $P_j(a)\subset J_j$, where $J_j$ is the midset of two distinct
points of $A_j$, a circle. By Lemma~\ref{lem:rigidity} applied to $(a,b)\in G$, each point of a
collected arc has a neighbourhood subarc in some $P_j(a)$: nearby pairs $(a',b)$ have the same
midset near that point, so $d(z,a')=d(z,b)=d(z,a)$ for $a'$ near $a$.

\emph{Step 4: collected arcs are disjoint or equal, and countable.} If two collected arcs meet at a
point $y$, subarcs of both around $y$ lie in one circle $J_j$ (take the larger index), and each is a
relative neighbourhood of $y$ there; so the arcs coincide near $y$. Their intersection is thus open
in each arc, and closed in each because both are closed in $O$; so the arcs are equal. Each
collected arc contains an open subarc of some $J_j$, and a circle contains only countably many
disjoint open arcs, so there are only countably many collected arcs.

\emph{Step 5: the distance to $a$ separates collected observers.} The function $h_a=d(a,\cdot)$ is
injective on $\bigcup_jP_j(a)$. Indeed, if distinct $z,z'$ there had $d(a,z)=d(a,z')$, then for
large $j$ both have constant distance to the points of $A_j$, with the same constant, so the open
subset $A_j$ of the plane chart $O$ lies in the circle $M(z,z')$, which is impossible (a circle has
empty interior in the plane).

\emph{Step 6: excluding arcs that return to the base.} Let $C$ be the closure of a collected arc
with both endpoints $c_1,c_2$ on $B$ (corners count as points of $B$). Then $C$ separates $X$.
Indeed, in the chart coordinates $C\cup[c_1,c_2]$ is a Jordan curve, and its bounded complementary
domain $Q$ (the \emph{pocket}) lies in $O$, because the lower half-plane and $B\setminus[c_1,c_2]$
lie in the unbounded domain. The set $Q\cup(c_1,c_2)$ is open in $X\setminus C$ (using half-disc
neighbourhoods in the larger chart along the base), and it is relatively closed in $X\setminus C$
because its closure $Q\cup C\cup[c_1,c_2]$ is compact and meets $X\setminus C$ only in
$Q\cup(c_1,c_2)$, the corners $c_1,c_2$ lying on $C$. Its complement in $X\setminus C$ is nonempty
(it contains points of $O$ near $S$). Now the set $\{b\in L\cup L':\ C\subset M(a,b)\}$ is
relatively closed. If it contained an open disc $V_0$, every observer on $C$ would have constant
distance on $V_0$, so $C$ would lie in $M(v,w)$ for all distinct $v,w\in V_0$, and
Lemma~\ref{lem:shared} would make $X\setminus C$ path connected. So this set is nowhere dense.
Remove these countably many nowhere dense sets and choose $b_l\in L$ and $b_r\in L'$ in the
remaining comeagre parts of $G_a$. For these two choices, the closure of every same-sign component
meets $S$.

\emph{Step 7: a same-sign contact on each half of the base.} Put $K=K_{(a,b_l)}$, identify the base
with a horizontal interval in the chart coordinates (writing $l,p$ also for their horizontal
coordinates), and for small $\eta>0$ let $\Omega=(l-\eta,p+\eta)\times[0,\eta)\subset H$ be a thin
strip along $[l,p]$; its closure misses $S$ and the corners. Since $l,p\notin K$ and $K$ is closed,
we may take $\eta$ so small that the vertical segments $\{l\}\times[0,\eta/2]$ and
$\{p\}\times[0,\eta/2]$ miss $K$; their upper endpoints $l',p'$ lie in $\Omega\cap O$. Let
$\Theta=[l-\eta/2,p+\eta/2]\times[\eta/4,3\eta/4]$, a compact subset of $\Omega\cap O$ whose
interior is connected and contains $l',p'$. By Step~2 (with $b=b_l$) the components of $K\cap O$
are open arcs, closed in $O$; only finitely many of them meet $\Theta$. Their union is a properly
embedded $1$-manifold with finitely many components in the plane domain $O$, hence tame: some
homeomorphism of $O$ carries it onto a PL $1$-submanifold \cite[Sections~9--10]{Moise}. In these
tamed coordinates join $l'$ to $p'$ by a simple PL arc in $\intr\Theta$ in general position with
respect to that union and meeting the two vertical segments only at $l'$ and $p'$ (their parts in
$\Theta$ are slits from the bottom edge, so $\intr\Theta$ minus them stays connected); it misses
the other components of $K\cap O$, which do not meet $\Theta$. Together with the two vertical
segments this gives a simple arc $\gamma$ from $l$ to $p$, lying in $\Omega$ and in $O$ except at
its ends, which crosses $K$ transversally in finitely many points, at each of which $K$ is a single
strand. Close $\gamma$ to a simple closed curve $\Lambda$ by a return arc from $p$ to $l$ which,
except at its endpoints, lies in the open mirror strip $(l-\eta,p+\eta)\times(-\eta,0)$ of a
fictitious lower half-plane glued to the chart along the free edge. For $y\in K\setminus\gamma$ let
$\omega(y)\in\Z/2$ be the winding number mod~$2$ of $\Lambda$ around $y$ if $y$ lies in the boundary
chart (doubled along the free edge, and regarded as an open subset of $\R^2$), and $\omega(y)=0$
otherwise. Since $\Lambda$ lies in $\Omega$ and its mirror image, $\omega=0$ near $S$, near the
corners and outside $\Omega$, so $\omega$ is locally constant on $K\setminus\gamma$ (near points of
$B$ the curve $K$ stays in $H$, and $\Lambda$ meets $B$ only at $l,p\notin K$). At each crossing
$\omega$ changes, since $\Lambda$ is simple and $K$ crosses it transversally. Going once around the
circle $K$ the number of changes is even, so $\gamma$ crosses $K$ an even number
of times. On the other hand $f_{(a,b_l)}$ has opposite signs at $l$ and $p$, so $\gamma$ crosses an
odd number of sign-changing strands. Therefore $\gamma$ crosses at least one same-sign strand
(\figref{fig:parity}).

\emph{Step 8: the contradiction.} Take strips $\Omega_k$ as above with $\eta_k\downarrow 0$, and the
corresponding paths $\gamma_k$. Each $\gamma_k$ crosses some same-sign component of $K\cap O$. Each
such component has closure meeting $S$ (Step~6) and comes within
$\varepsilon_k=\sup_{y\in\Omega_k}d(y,[l,p])$ of $[l,p]$, where $\varepsilon_k\to 0$; so for large
$k$ its diameter is at least $d([l,p],S)/2>0$. A circle contains only finitely many pairwise
disjoint arcs of diameter bounded below: by uniform continuity of a parametrization $S^1\to K$,
their parameter intervals have lengths bounded below. Hence one same-sign component is crossed by
$\gamma_k$ for infinitely many $k$, and therefore comes within $\varepsilon_k$ of $[l,p]$ for
infinitely many $k$; its closure meets $[l,p]$. Since $l,p\notin K$ and the open arc lies in $O$, it
does so at an endpoint in $(l,p)$; its other endpoint lies on $S$. The same argument with $b_r$
gives a collected arc from a point of $(p,r)$ to $S$. These two collected arcs have different base
endpoints, so they are distinct, hence disjoint (Step~4). On each, $h_a$ is less than $\delta/4$ at
the base endpoint and more than $7\delta/8$ at the endpoint on $S$, so each contains an observer
with $h_a=\delta/2$. These are two distinct points of $\bigcup_jP_j(a)$ with the same value of
$h_a$, contradicting Step~5.
\end{proof}

\emph{What fails without Step 6.} A crosscut of a planar domain need not separate it (an arc
joining the two boundary circles of an annulus does not), so one cannot argue directly with
arbitrary crosscuts. The free edge is used to make arcs that return to the edge separate (they cut
off a pocket), and such arcs are then excluded by the shared-arc lemma. See \figref{fig:pockets}.

\begin{figure}[ht]
\centering
\includegraphics{fig12.pdf}
\caption{The boundary argument. A half-disc $H$ on the free edge $B$, the base points $l,p,r$ and
a site $a$ near $p$. For suitable second sites $b_l$ and $b_r$, same-sign arcs run from $(l,p)$
and from $(p,r)$ to the artificial semicircle $S$. Both meet the level $h_a=\delta/2$ (red points),
but distinct observers on same-sign arcs must have distinct distances to $a$.}\label{fig:boundary}
\end{figure}

\begin{corollary}\label{cor:polyhedra}
Among nondegenerate finite polyhedra, exactly those homeomorphic to $S^2$ admit a compatible metric
all of whose midsets are circles.
\end{corollary}

\begin{proof}
Let $X$ be such a polyhedron with such a metric. It is connected by Lemma~\ref{lem:connected}.
Steps 1--3 of the proof of Corollary~\ref{cor:pseudo}, which do not use the hypothesis on $\Ch^2$,
show that every maximal simplex is a triangle and every edge lies in one or two triangles. An
interior point of an edge with only one triangle has a boundary chart, which is excluded by
Theorem~\ref{thm:boundary}. So every edge lies in exactly two triangles, and the sum of all
triangles (there is at least one) is a nonzero mod-$2$ cycle; by step 4 of that proof,
$\Ch^2(X;\F_2)\ne 0$, and Corollary~\ref{cor:pseudo} gives $X\cong S^2$. The converse is
Example~\ref{ex:round}.
\end{proof}

\begin{corollary}\label{cor:semialgebraic}
A nondegenerate compact connected semialgebraic subset of a Euclidean space, with any compatible
metric with circle midsets, is homeomorphic to $S^2$.
\end{corollary}

\begin{proof}
A compact semialgebraic set is homeomorphic to a finite polyhedron \cite[Theorem~3.12]{Coste};
apply Corollary~\ref{cor:polyhedra}.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{fig13.pdf}
\caption{Why pockets are needed. Left: an arc whose two endpoints lie on the free edge cuts off a
pocket and separates. Right: in general a crosscut need not separate a planar
domain.}\label{fig:pockets}
\end{figure}

\begin{figure}[ht]
\centering
\includegraphics{fig14.pdf}
\caption{The parity count of Step~7. The path $\gamma$ from $l$ to $p$ in the thin strip $\Omega$
(upper half of the dotted rectangle), closed by a return arc (dashed) in the mirror strip of a
fictitious lower half-plane, crosses the circle $K$ an even number of times (red points). Since
$f>0$ at $l$ and $f<0$ at $p$, it crosses an odd number of sign-changing strands, so it also crosses
a same-sign strand. Here there is one crossing of each kind; the signs of $f$ on the two local
sides of each strand are marked.}\label{fig:parity}
\end{figure}

\section{The exchange graph}\label{sec:graph}

In this section $n=2$, $F$ is a field, and $H=\Ch^1(X;F)$.

\emph{Idea.} For circle midsets the exchange argument does not kill $\Ch^1$, but it still produces a
combinatorial structure: each pair of sites decides, for classes vanishing on the midset, which
part lives on which side. These decisions vary upper semicontinuously and are reversed by the swap,
which is exactly what is needed for an equivariant map to a graph with a free involution, hence to
the circle (\figref{fig:graph}). An equivariant map from the deleted product to the circle is the
classical certificate of planarity for graphs.

\begin{theorem}\label{thm:exchange-graph}
If $\dim_FH\ge 2$, then $T$ admits a continuous map to $S^1$ that is equivariant for the swap on $T$
and the antipodal map on $S^1$. Consequently $X$ embeds in $S^2$.
\end{theorem}

\begin{proof}
\emph{Step 1: the side projection.} Since $K_t$ is connected,
$\Ch^0(D_t^-)\oplus\Ch^0(D_t^+)\to\Ch^0(K_t)$ is surjective, so by (C1) restriction
$H\to\Ch^1(D_t^-)\oplus\Ch^1(D_t^+)$ is injective, with image the kernel of the difference map to
$\Ch^1(K_t)$. If $v\in H$ and $v|_{K_t}=0$, there is therefore a unique $P_t(v)\in H$ restricting to
$v$ on $D_t^-$ and to $0$ on $D_t^+$. Then $v-P_t(v)$ restricts to $0$ on $D_t^-$ and to $v$ on
$D_t^+$, and $P_{\tau t}(v)=v-P_t(v)$.

\emph{Step 2: labels.} Fix a two-dimensional subspace $V\subset H$ and put
$E_t=\ker(V\to\Ch^1(K_t))$. Since $\dim\Ch^1(K_t)\le 1$, $\dim E_t\in\{1,2\}$. The \emph{label} of
$t$ is the linear map $P_t:E_t\to H$ together with its domain. Order labels by extension of maps.
For each basis vector $v$ of $E_t$, the classes $P_t(v)$ and $v-P_t(v)$ vanish on neighbourhoods of
$D_t^+$ and $D_t^-$ respectively (C2), hence on $D_s^+$ and $D_s^-$ for $s$ near $t$
(Lemma~\ref{lem:stability}). Then $v|_{K_s}=0$ and, by uniqueness, $P_s(v)=P_t(v)$. So \emph{every
label is extended by the labels of all nearby pairs}.

\emph{Step 3: the graph.} Let $\Gamma$ be the order complex of the set of labels that occur. A
strictly increasing chain has length at most two (domains of dimensions one and two), so $\Gamma$
is a graph, whose edges join a rank-one label to a rank-two label extending it; we give $\Gamma$ the
weak (CW) topology. The swap acts on labels by $(E,P)\mapsto(E,v\mapsto v-P(v))$; it preserves the
order (if $P'$ extends $P$, then $\mathrm{id}-P'$ extends $\mathrm{id}-P$), so it acts on $\Gamma$
simplicially. It has no fixed label: if $P(v)=v-P(v)$ for some $v\ne 0$ in $E$, this class vanishes
on both closed sides, hence is zero by injectivity, and then $v=P(v)+(v-P(v))=0$. Since the swap
preserves ranks, it also fixes no edge and reverses no edge. So the swap acts freely on $\Gamma$.

\emph{Step 4: a map to the graph.} Let $\Lambda\subset T$ be the set of pairs with rank-one labels
and $\Lambda_i$ the set with label $i$. By Step~2, the rank-two locus is open, so $\Lambda$ is
closed. Near any pair $t$ only labels extending the label of $t$ occur; hence a neighbourhood of
$t$ meets at most one $\Lambda_i$ (none if $t$ has rank two, and only
$\Lambda_{\mathrm{label}(t)}$ otherwise). So $\{\Lambda_i\}$ is a discrete family, each
$\Lambda_i$ is closed (a limit of points of $\Lambda_i$ has label $i$), and
$\Lambda\setminus\Lambda_i$ is closed. For each rank-two label $j$ the set $O_j$ of pairs with label
$j$ is open. Choose pairwise disjoint open sets $W_i\supset\Lambda_i$ inside the open sets where the
label extends $i$; with the swap-invariant metric
$d_T((x,y),(x',y'))=d(x,x')+d(y,y')$ on $T$ one may take
$W_i=\{t:\ d_T(t,\Lambda_i)<d_T(t,\Lambda\setminus\Lambda_i)/3\}$ intersected with that open set
(with $d_T(t,\varnothing)=\infty$), which makes the choice equivariant. The sets $W_i,O_j$ cover
$T$; each point lies in at most one $W_i$ and one $O_j$; and $W_i\cap O_j\ne\varnothing$ implies
that $j$ extends $i$. Take a locally finite partition of unity $(\varphi_C)$ subordinate to this
cover and indexed by its members $C$ (the cover is swap-invariant: $\tau W_i=W_{\tau i}$ and
$\tau O_j=O_{\tau j}$). The functions
$\psi_C(t)=\frac12\bigl(\varphi_C(t)+\varphi_{\tau C}(\tau t)\bigr)$ form an equivariant partition
of unity subordinate to the same cover. Its barycentric map sends $t$ to the point of the nerve
with barycentric coordinates $(\psi_C(t))_C$; the nerve is a subcomplex of $\Gamma$ (a member $W_i$
corresponds to the vertex $i$, a member $O_j$ to the vertex $j$), and by local finiteness the map
takes values locally in a finite subcomplex, so it is continuous for the weak topology. It is
equivariant by construction.

\emph{Step 5: to the circle.} Send the two vertices of each swap orbit to an antipodal pair of
points of $S^1$, map one edge of each edge orbit by any path between the images of its endpoints,
and map the partner edge by the antipodal path. This gives an equivariant map $\Gamma\to S^1$, and
the composite $T\to S^1$ is the required map.

\emph{Step 6: planarity.} For a triangulated graph $P\subset X$ write
\[
D(P)=\bigcup_{\substack{\sigma,\eta\in P,\\ \sigma\cap\eta=\varnothing}}|\sigma|\times|\eta|
\subset T
\]
for its simplicial deleted product, with the swap $(x,y)\mapsto(y,x)$. If $X$ contained a
subdivision of $K_5$ or $K_{3,3}$, restricting the map of Step~5 to its simplicial deleted product
would give an equivariant map $D(P)\to S^1$. This is impossible. The mod-$2$ van Kampen
obstruction of a graph is the square $w_1(\xi)^2$ of the first Stiefel--Whitney class of the line
bundle $\xi$ associated with the double cover of the deleted product over its quotient by the swap
\cite[Section~3]{Melikhov}; an equivariant map to $S^1$ pulls $w_1(\xi)$ back from $\R P^1$, where
its square vanishes; and the obstruction of $K_5$ and of $K_{3,3}$ is nonzero
\cite[Section~3]{Melikhov}, \cite[proof of Theorem~6.2]{CGN}; for a subdivision one restricts to the
deleted product of the original graph, which is contained in that of the subdivision. By
Section~\ref{ss:lc} and Lemma~\ref{lem:twopoint}, $X$ is a Peano continuum without cut points. By
Claytor's theorem \cite{Claytor} (see \cite{Thomassen} for a short proof), a Peano continuum without
cut points that contains neither $K_5$ nor $K_{3,3}$ embeds in $S^2$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{fig15.pdf}
\caption{The exchange graph $\Gamma$. Vertices are labels (rank one or two), edges join a rank-one
label to a rank-two label extending it, and the swap acts freely. Partner vertices go to antipodal
points of the circle, and partner edges to antipodal arcs.}\label{fig:graph}
\end{figure}

\section{Subcontinua of surfaces}\label{sec:surfaces}

In this section $n=2$. We first treat subcontinua of the sphere, then use them to bound the first
cohomology, and finally pass to closed surfaces.

\subsection{The planar case}\label{ss:planar}
We use the following classical facts about a Peano continuum $Z\subset S^2$
\cite[Theorem~8.5]{HruskaWalsh}. If $Z$ has no cut points, then the boundary of each component of
$S^2\setminus Z$ (a \emph{hole}) is a simple closed curve, and along any sequence of distinct holes
the diameters tend to zero. If moreover $Z$ has no separating pair of points, then two distinct hole
boundaries share at most one point, and the hole boundaries are intrinsic: they are exactly the
embedded circles in $Z$ whose removal does not disconnect $Z$ \cite[proof of
Proposition~8.6]{HruskaWalsh}; see also \cite[Theorem~6]{RichterThomassen}. In particular they then
do not depend on the embedding; we call them \emph{peripheral circles}. A hole $U$ with $\partial
U=J$ is a whole component of $S^2\setminus J$ (it is open, and closed in $S^2\setminus J$), so near
each point of $J$ it fills exactly one local side of $J$.

\emph{Idea.} A proper planar subcontinuum $X$ with infinitely many holes is planar, so the exchange
graph alone gives no contradiction. The extra edge $e$ makes the space non-planar, and the question
becomes whether the equivariant map can be extended across the new cells $e\times B$. Two
cohomology classes supported near $p$ and near $q$ (detecting pairs of small holes) force the map at
$(p,x)$ and at $(q,x)$ into two quarter planes that can be joined through the point $c$
(\figref{fig:planar}). The extension then contradicts the van Kampen obstruction.

\begin{proposition}\label{prop:planar}
If $X$ embeds in $S^2$, then $X\cong S^2$.
\end{proposition}

\begin{proof}
Regard $X\subset S^2$ and suppose $X\ne S^2$. By Lemma~\ref{lem:twopoint}, $X$ is a Peano continuum
without cut points and without separating pairs, so all the facts above apply, to $X$ and to any
other embedded copy of $X$.

\emph{Step 1: infinitely many holes.} If there were only finitely many holes, choose a point $p$ on
one hole boundary and on no other (possible, since two boundaries share at most one point). By the
Schoenflies theorem there are coordinates near $p$ in which that boundary is a straight line; a
small round disc around $p$ in these coordinates meets only that hole, which fills one of its
halves, and so gives a boundary chart of $X$ at $p$, contrary to Theorem~\ref{thm:boundary}. So
there are infinitely many holes. Choose distinct holes $U,V$ and points $p\in\partial U$,
$q\in\partial V$ lying on no other hole boundary (the exceptional points of $\partial U$ form a
countable set, one for each other hole). Every neighbourhood of $p$ meets infinitely many holes:
otherwise a smaller disc around $p$ would meet only $U$ and give a boundary chart. The same holds
at $q$ (\figref{fig:planar}).

\emph{Step 2: adding an edge.} Form $Y=X\cup e$ by attaching an arc $e$ with endpoints $p,q$ and
interior disjoint from $X$. Then $Y$ is a Peano continuum without cut points. It is not planar: in
an embedding of $Y$ in $S^2$, the interior of $e$ lies in one hole of the embedded copy of $X$,
whose boundary is a peripheral circle containing both $p$ and $q$; but $p$ and $q$ lie on no common
peripheral circle. By Claytor's theorem \cite{Claytor,Thomassen}, $Y$ contains a subdivision $G$ of
$K_5$ or $K_{3,3}$. Since $X$ is planar, $G$ meets the interior of $e$. Every point of $\intr e$ has
a neighbourhood in $Y$ that is an open interval, so a point of $G\cap\intr e$ has degree at most two
in $G$; it has degree at least two, since a subdivided $K_5$ or $K_{3,3}$ has no vertex of degree
one. So it is not a branch point of $G$ and has a two-sided neighbourhood in $G$. Hence
$G\cap\intr e$ is open and closed in $\intr e$, so $e\subset G$, and $e$ lies in a single edge of the
underlying $K_5$ or $K_{3,3}$; triangulate $G$ with the branch vertices and $p,q$ as vertices, so
that $e$ is one edge with vertices $p,q$. Let $L=G\setminus\intr e\subset X$, and let $B$ be the
union of the closed simplices of $L$ disjoint from $e$; it is compact and misses $p,q$.

\emph{Step 3: two classes supported near the endpoints.} First choose disjoint closed discs
$N_p\ni p$ and $N_q\ni q$ in $S^2$ so small that every $z\in N_p\cap X$ satisfies
$d(z,p)<d(p,B)/3$, and similarly at $q$ (possible because $X\to S^2$ is an embedding). Then
$d(z,x)\ge d(p,x)-d(z,p)>2d(p,B)/3>d(z,p)$ for all $x\in B$: we say $N_p\cap X$ \emph{strictly
favours} $p$ against $B$. Next, since infinitely many holes meet $\intr N_p$ and $\intr N_q$, choose
four distinct holes $h_1,h_2$ meeting $\intr N_p$ and $h_3,h_4$ meeting $\intr N_q$, and points
$y_i\in h_i\cap\intr N_{p\text{ or }q}$. By Alexander duality (C4) the classes $[y_1]-[y_2]$ and
$[y_3]-[y_4]$ in $\tilde H_0(S^2\setminus X;\F_2)$ give classes $v_1,v_2\in\Ch^1(X;\F_2)$, linearly
independent because the four holes are distinct components. By naturality of (C4), $v_1$ vanishes
on $X\setminus\intr N_p$, because $y_1$ and $y_2$ are joined inside $\intr N_p$, in the complement
of that set; similarly $v_2$ vanishes on $X\setminus\intr N_q$.

\emph{Step 4: a constrained equivariant map.} By Lemma~\ref{lem:requirements} below there is an
equivariant map $g:D(L)\to S^1\subset\R^2$ on the simplicial deleted product of $L$ such that
$g(p,x)$ has negative first coordinate and $g(q,x)$ has negative second coordinate for all $x\in B$.

\emph{Step 5: extending over the new cells.} Parametrize $e$ from $p$ to $q$ and let
$c=(-1,-1)/\sqrt2$. For $x\in B$, on the first half of $e$ join $g(p,x)$ to $c$, and on the second
half join $c$ to $g(q,x)$, by normalized straight segments; the first coordinate is negative along
the first segment and the second coordinate along the second, so the normalization is continuous.
Call the resulting map $g_e:e\times B\to S^1$, and define the map on $B\times e$ by
$(x,y)\mapsto-g_e(y,x)$. The new cells of $D(G)$ are exactly the products of $e$ with simplices of
$L$ disjoint from $e$, and their transposes, and the new map agrees with $g$ on their faces. This
gives an equivariant map $D(G)\to S^1$, which is impossible by the van Kampen obstruction as in
Theorem~\ref{thm:exchange-graph}; the obstruction survives subdivision because the deleted product
of a subdivision contains all products of originally disjoint simplices.
\end{proof}

\begin{lemma}\label{lem:requirements}
In the situation of the proof of Proposition~\ref{prop:planar} there is a continuous map
$g:D(L)\to S^1$ with $g(y,x)=-g(x,y)$, such that $g(p,x)$ has negative first coordinate and
$g(q,x)$ has negative second coordinate for all $x\in B$.
\end{lemma}

\begin{proof}
Run the construction of Theorem~\ref{thm:exchange-graph} on the closed, swap-invariant subspace
$T'=D(L)\subset T$ (with the subspace topology), with $F=\F_2$ and $V_0=\langle v_1,v_2\rangle$ in
place of $V$. Steps 1--5 of that proof restrict to $T'$ without change.

\emph{Requirements.} Say a label \emph{requires a negative $i$-th coordinate} if $v_i$ is in its
domain and $P(v_i)=v_i$, and a \emph{positive $i$-th coordinate} if $v_i$ is in its domain and
$P(v_i)=0$. Extension of labels preserves requirements, and the swap reverses them. For $t=(p,x)$
with $x\in B$, the closed side $D_t^+=\{d(\cdot,p)\ge d(\cdot,x)\}$ misses $N_p\cap X$ by strict
favouring, so $v_1$ vanishes on $D_t^+$. Hence $v_1\in E_t$ and $P_t(v_1)=v_1$: the label of
$(p,x)$ requires a negative first coordinate. Likewise the label of $(q,x)$ requires a negative
second coordinate.

\emph{The map.} In Step~4 of the proof of Theorem~\ref{thm:exchange-graph}, additionally shrink each
$W_i$ to miss each of the four closed sets $\{p\}\times B$, $\{q\}\times B$, $B\times\{p\}$,
$B\times\{q\}$ whose labels carry a requirement that $i$ lacks; this is possible because
$\Lambda_i$ misses such a set, and it can be done equivariantly. Then at every point of
$\{p\}\times B$ each active vertex requires a negative first coordinate, and similarly for the
other three sets. Send each vertex to a point of $S^1$ satisfying all its requirements, partners to
antipodal points. Map each edge into the set of points satisfying the requirements of its rank-one
endpoint, which also contains the image of the rank-two endpoint (whose requirements include those
of the rank-one endpoint); this set is the circle, an open semicircle or an open quarter-circle,
hence path connected. Use antipodal paths on partner edges. The composite has the required
properties.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{fig16.pdf}
\caption{The planar case. Peripheral circles $\partial U$ and $\partial V$ carry points $p,q$ near
which infinitely many small holes accumulate (green). Classes $v_1,v_2$ detect pairs of small holes
inside the discs $N_p,N_q$. The abstract edge $e$ joins points on distinct peripheral circles, so
$X\cup e$ is not planar.}\label{fig:planar}
\end{figure}

\subsection{The rank of first cohomology}\label{ss:rank}

\begin{corollary}\label{cor:rank}
If $n=2$, then $\dim_F\Ch^1(X;F)\le 1$ for every field $F$.
\end{corollary}

\begin{proof}
If $\dim_F\Ch^1(X;F)\ge 2$, then $X$ embeds in $S^2$ by Theorem~\ref{thm:exchange-graph}, so
$X\cong S^2$ by Proposition~\ref{prop:planar}, and $\Ch^1(S^2;F)=0$, a contradiction.
\end{proof}

\subsection{Closed surfaces}\label{ss:closed-surfaces}

\begin{lemma}\label{lem:capping}
Let $Z$ be a nondegenerate Peano continuum without cut points, embedded as a proper subset of a
closed connected surface $M$, with $\dim_{\F_2}\Ch^1(Z;\F_2)<\infty$. Then $Z$ contains an open arc
or a boundary chart.
\end{lemma}

\begin{proof}
\emph{Step 1: finitely many complementary components.} All coefficients are $\F_2$. The exact
sequence of the pair $(M,Z)$ contains $\Ch^1(Z)\to\Ch^2(M,Z)\to H^2(M)\cong\F_2$. Moreover
$\Ch^2(M,Z)\cong H^2_c(M\setminus Z)=\bigoplus_WH^2_c(W)$, the sum over the components $W$ of
$M\setminus Z$ \cite[Chapter~6, Section~6]{Spanier}; on manifolds this compactly supported
cohomology agrees with the singular one, and by mod-$2$ Poincar\'e duality for (possibly
noncompact) surfaces $H^2_c(W)\cong\F_2$ \cite[Section~3.3]{Hatcher}. So $M\setminus Z$ has at most
$1+\dim\Ch^1(Z)$ components. The frontier of $Z$ in $M$ is nonempty since $M$ is connected.

\emph{Step 2: capping a disc.} Choose a closed coordinate disc $D\subset M$ centred at a frontier
point, so small that $Z\not\subset D$. Glue an external closed disc $D_{\mathrm{out}}$ to $D$ along
$\partial D$, forming a sphere $\Sigma$, and put $Z'=(Z\cap D)\cup D_{\mathrm{out}}$
(\figref{fig:capping}). We check that $Z'$ is a Peano continuum without cut points. Identify
$\Sigma$ with $\R^2\cup\{\infty\}$ so that, in the coordinates of a coordinate neighbourhood
$U\supset D$ of $M$, $D$ is the closed unit disc and $D_{\mathrm{out}}$ is the closure of its
complement; near $\partial D$ we measure distances on both sides with the Euclidean metric of
$\R^2$.
\begin{itemize}
\item \emph{Local connectedness.} At points of $Z\cap\intr D$ this is local connectedness of $Z$,
and at points of $\intr D_{\mathrm{out}}$ it is clear. Points of $\partial D\setminus Z$ have a
neighbourhood in $Z'$ contained in $D_{\mathrm{out}}$, because $Z$ is closed. Let
$x\in Z\cap\partial D$. Given a small $\varepsilon>0$, take a connected open neighbourhood
$N\subset U$ of $x$ in $Z$ of diameter $<\varepsilon$; it is arcwise connected. For $y\in N\cap D$,
follow an arc in $N$ from $y$ to $x$ up to its first point $v$ on $\partial D$. This initial arc
lies in $Z\cap D\subset Z'$. Join $v$ to $x$ by the shorter arc of $\partial D$, which lies in
$D_{\mathrm{out}}\subset Z'$ and has length at most $(\pi/2)|v-x|<(\pi/2)\varepsilon$. Points of
$D_{\mathrm{out}}$ near $x$ are joined to $x$ inside $D_{\mathrm{out}}$. Hence every point of $Z'$
sufficiently near $x$ lies in a connected subset of $Z'$ containing $x$ of diameter less than
$4\varepsilon$, so $Z'$ is connected im kleinen at $x$. A space that is connected im kleinen at
every point is locally connected \cite[Chapter~V]{Nadler}. (Connectedness of $Z'$ is proved next.)
\item \emph{Connectedness and no cut points.} Let $w\in Z'$. Every point of $Z\cap\intr D$ other
than $w$ is joined to $\partial D$ in $Z'\setminus\{w\}$: since $Z\setminus\{w\}$ is connected and
open in the Peano continuum $Z$, it is arcwise connected, so there is an arc in $Z\setminus\{w\}$ to
a point of $Z$ outside $D$; stop it at its first point on $\partial D$. If
$w\notin\intr D_{\mathrm{out}}$, then $D_{\mathrm{out}}\setminus\{w\}$ is connected and contains
$\partial D\setminus\{w\}$; if $w\in\intr D_{\mathrm{out}}$, then $D_{\mathrm{out}}\setminus\{w\}$
is still connected. In all cases $Z'\setminus\{w\}$ is connected.
\end{itemize}

\emph{Step 3: finitely many holes near the centre.} The holes of $Z'$ in $\Sigma$ lie in $\intr D$,
have Jordan boundaries and form a null family \cite[Theorem~8.5]{HruskaWalsh}; these two facts need
only that $Z'$ is a Peano continuum without cut points. Fix a smaller concentric disc
$D'\subset\intr D$. Only finitely many holes meeting $D'$ have closure touching $\partial D$, since
their diameters are bounded below. Every other hole meeting $D'$ is open in $M\setminus Z$ with
boundary in $Z$, hence a component of $M\setminus Z$; there are finitely many of these by Step~1. So
only finitely many holes meet $D'$, and since the centre is a frontier point, one of their
boundaries, say $J$, passes through it.

\emph{Step 4: an arc or a chart.} Take a subarc $\alpha\subset J\cap\intr D'$. If another of the
finitely many boundaries shares an open subarc with $\alpha$, then near an interior point of the
shared arc each of the two holes fills one local side (as recalled before
Proposition~\ref{prop:planar}), and since they are disjoint they fill opposite sides; so $Z$ is
locally that arc: an open arc in $Z$. Otherwise the other boundaries meet $\alpha$ in a closed
nowhere dense set; at a point of $\alpha$ off this set, a small disc sees only $J$ and its hole, and
the Schoenflies theorem gives a boundary chart of $Z$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{fig17.pdf}
\caption{Capping. A disc $D$ centred on the frontier of $Z$ is capped by an external disc (drawn as
the orange ring around $D$, glued along $\partial D$). The resulting planar continuum $Z'$ has only
finitely many holes meeting the smaller disc $D'$; a boundary point of one of them gives either an
open arc or a boundary chart.}\label{fig:capping}
\end{figure}

\begin{theorem}\label{thm:surfaces}
If $n=2$ and $X$ embeds in a closed connected surface $M$, then $X\cong S^2$.
\end{theorem}

\begin{proof}
\begin{sloppypar}
By Lemma~\ref{lem:twopoint}, $X$ is a Peano continuum without cut points, and by
Corollary~\ref{cor:rank}, $\dim\Ch^1(X;\F_2)\le 1$. If the embedding were not onto,
Lemma~\ref{lem:capping} would give an open arc or a boundary chart in $X$, excluded by
Lemma~\ref{lem:patches} and Theorem~\ref{thm:boundary}. So $X=M$ is a closed surface, and
Theorem~\ref{thm:manifolds} gives $X\cong S^2$.
\end{sloppypar}
\end{proof}

\section{Consequences under further hypotheses}\label{sec:further}

Besides the identification of covering dimension with manifold dimension, the proof of Theorem~B
for $n\ge 3$ uses the manifold hypothesis in three places: local contractibility (for semilocal
simple connectivity, the agreement of \v{C}ech and singular cohomology, and the homotopy type of a
CW complex), Poincar\'e duality (to compute $H_{n-1}$ and $H_n$), and the final topological
recognition. (The case $n=2$ uses only the mod-$2$ fundamental class of a closed surface, the
agreement of \v{C}ech and singular cohomology, and the classification of surfaces.) Replacing each
of these by a weaker structure gives the following. Throughout, finite-dimensionality is supplied
by Theorem~A: $\dim X=n$.

\begin{proposition}\label{prop:anr}
Let $n\ge 3$ and let $X$ be a continuum with spherical midsets of dimension $n-1$ that is an ANR.
Then:
\begin{enumerate}
\item[(a)] $\pi_1(X)=1$ and $H_i(X;\Z)=0$ for $1\le i\le n-2$;
\item[(b)] if $\Ch^n(X;\Q)\ne 0$ and $\Ch^n(X;\F_p)\ne 0$ for every prime $p$, then $X$ is
homotopy equivalent to $S^n$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(a)} A compact ANR is locally contractible, hence semilocally simply connected, so
$\pi_1(X)=1$ by Lemma~\ref{lem:pi1}. On a compact ANR, \v{C}ech and singular cohomology agree
(Section~\ref{ss:cohomology}), so Lemma~\ref{lem:vanishing} and the universal coefficient argument
in step~2 of the proof of Theorem~\ref{thm:manifolds} give $H_i(X;\Z)=0$ for $1\le i\le n-2$.

\emph{(b)} By West's theorem \cite{West}, every compact ANR has the homotopy type of a finite CW
complex; in particular the integral homology groups of $X$ are finitely generated. Let $F$ be $\Q$
or $\F_p$. By Lemma~\ref{lem:carrier}, $\Ch^{n-1}(X;F)=0$ and $\Ch^n(X;F)\cong F$, and
$\Ch^q(X;F)=0$ for $q>n$ by Lemma~\ref{lem:dim} and (C3). By the universal coefficient theorem,
\[
H^q(X;F)\cong\operatorname{Hom}(H_q(X),F)\oplus\operatorname{Ext}(H_{q-1}(X),F).
\]
\begin{itemize}
\item $q=n-1$: $\operatorname{Hom}(H_{n-1}(X),F)=0$ for $F=\Q$ and all $F=\F_p$; for a finitely
generated group this forces $H_{n-1}(X)=0$ ($F=\Q$ kills the rank, $F=\F_p$ the $p$-torsion).
\item $q=n$: since $H_{n-1}(X)=0$, $\operatorname{Hom}(H_n(X),F)\cong F$ for these $F$, so
$H_n(X)$ has rank one and $H_n(X)\otimes\F_p\cong\F_p$ for every $p$; hence $H_n(X)\cong\Z$.
\item $q>n$: $\operatorname{Hom}(H_q(X),F)=0$ for these $F$, so $H_q(X)=0$.
\end{itemize}
Together with (a), $X$ is a simply connected space of the homotopy type of a CW complex with the
integral homology of $S^n$. The Hurewicz and Whitehead theorems, as in step~4 of the proof of
Theorem~\ref{thm:manifolds}, give a homotopy equivalence $S^n\to X$.
\end{proof}

\emph{Comment.} Hypothesis (b) is the cohomological shadow of ``$X$ has a fundamental class''. The
carrier lemma converts it into vanishing in degree $n-1$, and the exchange lemma has already
handled degrees $1,\dots,n-2$. What remains between a homotopy sphere and a sphere is the local
topology. By Theorem~A and Borsuk's theorem that a finite-dimensional locally contractible
compactum is an ANR, the ANR hypothesis may be replaced by local contractibility.

Recall that an \emph{ANR homology $n$-manifold} is a locally compact ANR $X$ with
$H_*(X,X\setminus\{x\};\Z)\cong H_*(\R^n,\R^n\setminus\{0\};\Z)$ for all $x$. It is
\emph{resolvable} if there is a proper cell-like surjection onto it from a topological $n$-manifold
without boundary, and it has the \emph{disjoint disks property} if for every $\varepsilon>0$ any two
maps of the $2$-disc into $X$ can be $\varepsilon$-approximated by maps with disjoint images.

\begin{corollary}\label{cor:anrhm}
Let $n\ge 3$. A compact ANR homology $n$-manifold with a compatible metric whose midsets are
homeomorphic to $S^{n-1}$ is homotopy equivalent to $S^n$.
\end{corollary}

\begin{proof}
By Lemmas~\ref{lem:connected} and~\ref{lem:dim}, $X$ is connected and $\dim X=n$; in particular
$X$ is finite-dimensional, so it is a cohomology $n$-manifold over $\Z$ in the sense of Bredon
\cite[Chapter~V, Section~16]{BredonSheaf} (for locally contractible spaces Borel--Moore and
singular local homology agree). Its orientation sheaf is locally constant \cite{BredonWilder};
since $X$ is simply connected (Proposition~\ref{prop:anr}(a)) and locally path connected, it is
constant, so $X$ is orientable over $\Z$; a cohomology manifold over $\Z$ is one over every field
$F$, orientable if it is over $\Z$ \cite[Chapter~V, Section~16]{BredonSheaf}. Poincar\'e duality
for orientable compact connected cohomology manifolds \cite[Chapter~V, Section~9]{BredonSheaf}
gives $H^n(X;F)\cong F$ for sheaf cohomology with constant coefficients, which agrees with \v{C}ech
cohomology on paracompact spaces. Apply Proposition~\ref{prop:anr}(b).
\end{proof}

\begin{corollary}\label{cor:resolvable}
Let $n\ge 5$. A compact resolvable ANR homology $n$-manifold with the disjoint disks property,
equipped with a compatible metric whose midsets are homeomorphic to $S^{n-1}$, is homeomorphic to
$S^n$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:dim}, $\dim X=n$, so the compact ANR $X$ embeds in $\R^{2n+1}$ as a neighbourhood
retract: it is an ENR homology $n$-manifold. By Edwards' cell-like approximation theorem, a
resolvable ENR homology $n$-manifold with the disjoint disks property, $n\ge 5$, is a topological
$n$-manifold; see \cite[Section~24]{Daverman} for $n\ge 6$ and \cite{DavermanHalverson} for $n=5$.
Being compact with the local homology of $\R^n$ at every point, it is a closed manifold. Apply
Theorem~\ref{thm:manifolds}.
\end{proof}

\begin{corollary}\label{cor:cm2}
Let $n=2$. A compact cohomology $2$-manifold over $\Z$ in the sense of Bredon
\cite[Chapter~V, Section~16]{BredonSheaf}, with a compatible metric with circle midsets, is
homeomorphic to $S^2$.
\end{corollary}

\begin{proof}
A metrizable, locally compact cohomology $2$-manifold over $\Z$ is a topological $2$-manifold
\cite[Theorem~V.16.32]{BredonSheaf}. It has no boundary, because a cohomology $n$-manifold has the
local cohomology of $\R^n$ at every point. So $X$ is a closed surface, and
Theorem~\ref{thm:manifolds} gives $X\cong S^2$.
\end{proof}

\begin{corollary}\label{cor:gspace}
Let $2\le n\le 4$. If a nondegenerate compact Busemann $G$-space has spherical midsets of dimension
$n-1$, then it is homeomorphic to $S^n$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:dim} the space has dimension $n$. Busemann $G$-spaces of dimension at most $4$
are topological manifolds without boundary: Busemann for dimensions $1$ and $2$, Krakus for
dimension $3$ and Thurston for dimension $4$ \cite[Theorems~4.1, 4.4 and~4.5]{HalversonRepovs},
\cite{Krakus,Thurston}. (That there are no boundary points also follows from the homogeneity of
$G$-spaces.) Apply Theorem~\ref{thm:manifolds}.
\end{proof}

For example, the round sphere $S^n$ with its angular metric is a compact $G$-space with great-sphere
midsets, so Corollary~\ref{cor:gspace} is not vacuous.

\begin{remark}[how the hypotheses enter]
Proposition~\ref{prop:anr} uses local contractibility (and Theorem~A); Corollary~\ref{cor:anrhm}
adds the local homology of a manifold, which supplies the top class through duality;
Corollary~\ref{cor:resolvable} adds the resolvability and general position needed to recognize a
manifold; and Corollaries~\ref{cor:cm2} and~\ref{cor:gspace} use the classical theorems that
cohomology $2$-manifolds, and $G$-spaces of dimension at most $4$, are manifolds. For $n\ge 3$ the
midset hypothesis contributes the dimension, the vanishing of $\pi_1$ and of cohomology in degrees
$1,\dots,n-2$ (Proposition~\ref{prop:anr}(a)), and, in the presence of a top class, in degree
$n-1$ as well (Proposition~\ref{prop:anr}(b), Corollary~\ref{cor:anrhm}). In every dimension
$n\ge 3$ the remaining gap between a homotopy-sphere ANR homology manifold and a sphere is the
recognition problem for such spaces (resolvability, and the disjoint disks property for $n\ge 5$);
we do not know whether the midset hypothesis helps there.
\end{remark}

\section{Scope and limitations}\label{sec:scope}

\begin{enumerate}
\item[(1)] \emph{What remains open.} Conjecture~\ref{conj:main} is open for every $n\ge 2$. For
$n=2$, the results reduce the conjecture to spaces that are not finite polyhedra and do not embed
in closed surfaces, and they show that every counterexample is a two-dimensional Peano continuum
without cut points, separating pairs, free arcs, three-page books or boundary charts, with
$\dim_F\Ch^1(X;F)\le 1$ for every field $F$. They do not show that a counterexample is locally
planar anywhere.
\item[(2)] \emph{Why counting does not transfer.} In the argument of \cite{Almeida} for two-point
midsets, a perturbation that destroys a touch creates an isolated new zero, and counting zeros
gives a contradiction. In dimension two, the analogous perturbation creates a region of the
opposite sign which need not be isolated; it may extend along the rest of the midset. This is why
the arguments above use cohomology of the midset and its closed subsets rather than cardinalities.
\item[(3)] \emph{Why semicontinuity is the right continuity.} The midset map $t\mapsto K_t$ is upper
semicontinuous by Lemma~\ref{lem:stability}, and Hausdorff continuity on all of the space of pairs
is not used. The splittings of Lemma~\ref{lem:vanishing} (cohomological) and Lemma~\ref{lem:pi1}
(group-theoretic) and the labels of Theorem~\ref{thm:exchange-graph} are locally constant, or
extend nearby, under upper semicontinuous motion alone. Lemma~\ref{lem:param} obtains
parametrizations that vary continuously in the uniform topology only relative to a dense $G_\delta$
set of pairs; the winding parities used in Lemma~\ref{lem:rigidity} are made locally constant on
an open rectangle by the odd-degree map of Lemma~\ref{lem:param}.
\item[(4)] \emph{Where the hypotheses of Theorem~C are used.} The polyhedral structure is used to
reduce to pseudo-surfaces (Corollary~\ref{cor:pseudo}), and the surface embedding to apply plane
topology (Jordan boundaries of holes, Schoenflies) in Proposition~\ref{prop:planar} and
Lemma~\ref{lem:capping}. Neither hypothesis restricts the metric.
\item[(5)] \emph{Where higher dimensions differ.} For $n\ge 3$ the analogues of
Lemma~\ref{lem:book} and Theorems~\ref{thm:boundary} and~\ref{thm:exchange-graph} would require the
topology of $(n-1)$-spheres in $n$-dimensional spaces, where wild embeddings exist. By contrast,
Lemmas~\ref{lem:stability}, \ref{lem:exchange-path} and~\ref{lem:connected}
to~\ref{lem:patches} hold for every $n$, and Lemma~\ref{lem:pi1} for every $n\ge 3$; they allow
wild embeddings of the midsets. The fundamental-group argument uses only that the midsets are
simply connected, that $X$ is a Peano continuum (Section~\ref{ss:lc}), and that $X$ is semilocally
simply connected.
\end{enumerate}

\end{document}